\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[table]{xcolor}
\colorlet{ink}{magenta!83!black}
\colorlet{heading}{magenta!9}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{introthm}{Theorem}

\title{Semicircular systems with prescribed quantum symmetries}
\author{Banica and ChatGPT}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct nonfree generators of the semicircular algebra with any prescribed orthogonal quantum symmetry group, all real unit linear combinations being standard semicircular. We characterize the possible frame sizes by restriction of invariant tensors and compute the largest size for the $7$ free easy orthogonal quantum groups. Every hyperplane can have the free semicircular law for classical groups, group duals generated by involutions and group-theoretical easy quantum groups. We obtain the same conclusion at finite levels of the higher hyperoctahedral series by constructing relations among walks on trees. When finitely many tensors define the group, one higher cumulant suffices. We determine exactly when scalar laws of self-adjoint matrix pencils of size $n$ recover joint moments only through order $2n$. Finally, the least matrix size testing complete isometry on subspaces of noncommutative $L^p$ is infinite outside the even integers and is $[m/2]+1$ for $p=2m$.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Can we have $3$ self-adjoint variables $x_1,x_2,x_3$ in a tracial probability space such that
\[
 E(x_1x_2x_3)=\lambda i\ne0
\]
while every plane in $\mathbb R^3$ gives a free semicircular pair? That is, for any orthonormal $\xi,\eta$ we want $\xi\cdot x,\eta\cdot x$ to be free standard semicircular.

We will see that this is possible. For small real $\lambda\ne0$ we can arrange that
\[
 E((\xi\cdot x)(\eta\cdot x)(\zeta\cdot x))=\lambda i\det(\xi,\eta,\zeta)
\]
for all $\xi,\eta,\zeta\in\mathbb R^3$, with all free cumulants of order $4$ and higher equal to zero. The quantum symmetry group of the resulting law is precisely $SO_3$.

There are several questions here. How much of a joint law do we see by looking at all its projections? How much symmetry can we prescribe while keeping these projections fixed? What happens if we allow matrix coefficients in our linear combinations?

Let $y=(y_1,\ldots,y_N)$ be a free standard semicircular family, and write $\mathcal A_N=C^*(y_1,\ldots,y_N)$ in the faithful trace representation. We consider other self-adjoint generators $x=(x_1,\ldots,x_N)$ of this same algebra. We say that $x$ is semicircular on the $s$-frames if $Px$ has the law of $Py$ for every real $s$ by $N$ matrix $P$ with $PP^t=1_s$. By quantum symmetry group we mean the largest compact quantum subgroup of $O_N^+$ preserving all ordered joint moments of $x$.

It is known from Bose, Dey and Ejsmont \cite{bde} and Lehner and Szpojankowski \cite{ls} that semicircularity on lines does not imply freeness. We have the following result.

\begin{introthm}
For any $N\geq2$ and any compact quantum subgroup $G\subset O_N^+$ there are nonfree self-adjoint generators $x$ of $\mathcal A_N$ with quantum symmetry group $G$ such that
\[
 \sum_i \xi_i x_i
\]
is standard semicircular for every real unit vector $\xi$. For classical $G$ we can require that $x$ be semicircular on every proper frame. In both cases we can take $x$ arbitrarily close in norm to $y$, with the same joint moments as $y$ up to any prescribed order.
\end{introthm}

For instance, we can take $G=\{1\}$. Every hyperplane then gives a free semicircular family, and the full law has no nontrivial quantum symmetry. In fact for each hyperplane we can find a trace preserving automorphism of $\mathcal A_N$ carrying the corresponding linear combinations of $x$ to those of $y$. We can choose these automorphisms continuously in the hyperplane, intertwining the action of its stabilizer in the prescribed group.

The analytic input is the free transport theorem of \cite{transport}, in the direction where we start with formal cumulants and obtain a positive law. The algebraic problem is to impose the invariant tensors of $G$ by cyclic cumulants which vanish on the prescribed frames. If finitely many tensors define $G$, one higher cumulant suffices. For $SO_N$ the least order of a single such cumulant is $N$ for odd $N$, $N+2$ for even $N\geq4$, and $6$ for $N=2$.

Let $f(G)$ be the largest size of the frames on which a nonfree system of exact symmetry $G$ can be semicircular. We require nonfreeness even for $G=O_N^+$. Write $Fix_G(k)$ for the space of fixed vectors of the $k$-th tensor power of the fundamental representation.

\begin{introthm}
For $G\subset O_N^+$ and $1\leq s<N$ we have $f(G)\geq s$ precisely when for some $k$ there exists a vector $0\ne w\in Fix_G(k)$ such that
\[
 P^{\otimes k}w=0
\]
for every real $s$-frame $P$. Equivalently, in some degree $k$ every $P^{\otimes k}$ fails to be injective on $Fix_G(k)$, allowing the vector in the kernel to depend on $P$.
\end{introthm}

Thus we can compute $f$ using the category of representations. Here is the answer for the free cases in the classification of orthogonal easy quantum groups.

\begin{introthm}
For the $7$ free easy orthogonal quantum groups in dimension $N\geq2$ we have
\[
 \begin{split}
 f(O_N^+)&=1,\\
 f(B_N^+)=f(B_N^{\prime+})=f(B_N^{\#+})=f(H_N^+)&=\min(2,N-1),\\
 f(S_N^+)=f(S_N^{\prime+})&=\min(3,N-1).
 \end{split}
\]
For every easy category containing the half-commutation partition we have $f(G)=N-1$.
\end{introthm}

The remaining hyperoctahedral families of Raum and Weber \cite{rw} lead to a question about walks on a tree. The number of returns of length $k$ on the $N$-regular tree grows at exponential rate $2\sqrt{N-1}$. Starting at $N=5$ this count no longer gives a dependence after projection to a hyperplane. For example, consider the $5$ vectors in $\mathbb R^4$
\[
 e_1,\quad e_2,\quad e_3,\quad e_4,\quad e_1+e_2+e_3+e_4 .
\]
Form tensor products along closed walks starting at the root, using one vector for each of the $5$ edge colors. These tensors are independent through degree $18$, and there is a linear dependence in degree $28$. More generally we obtain the following result.

\begin{introthm}
We have $f(G)=N-1$ for every diagonal group dual generated by $N$ involutions and every group-theoretical easy quantum group. For the easy quantum group $G_N^{(h)}$ generated on the category side by the rows
\[
 (a_1\ldots a_l a_l\ldots a_1)^2,\qquad 1\leq l\leq h,
\]
with distinct block names, we have $f(G_N^{(h)})=N-1$ for $h\geq2N-2$. For $N\geq3$ and $1\leq h<\infty$ the least order of a single higher cumulant giving this symmetry and standard semicircles on lines is $\max(8,4h)$.
\end{introthm}

For instance in dimension $5$ we can keep all the hyperplanes free at level $8$. At the limit $h=\infty$ we can still do this, but we need infinitely many higher cumulants.

Let us finally replace real linear combinations by self-adjoint pencils
\[
 Y_A(x)=\sum_{j=1}^N A_j\otimes x_j,\qquad A_j=A_j^*\in M_n(\mathbb C).
\]
We take the scalar law with respect to the product trace. All matrix sizes together recover the joint law, as in Collins and Dykema \cite{cd} and de la Salle \cite{dls}. At a given size we obtain the following result.

\begin{introthm}
Equality of the scalar laws of all pencils of size $n$ for $2$ bounded self-adjoint tracial $N$-tuples implies equality of their joint moments through degree $2n$. This is sharp exactly for $N\geq2n+1$. The first possible difference in degree $2n+1$ is alternating, and the volume form attains the bound at $N=2n+1$. Moreover, for each fixed $N\geq2$, $n\geq1$ and $G\subset O_N^+$ we can take nonfree generators $x$ of $\mathcal A_N$ with quantum symmetry group $G$ for which
\[
 Y_A(x)\quad\text{and}\quad Y_A(y)
\]
have the same scalar law for every such $A$.
\end{introthm}

For $n=1$ the sharpness example is the determinant in dimension $3$ that we started with. For $2$ variables the first undetermined orders at sizes $1,2,3$ are $4,6,10$ respectively. Even knowing the scalar $*$-laws of all complex pencils of one size cannot determine the joint law uniformly in the number of variables.

De la Salle \cite{dls} asks whether testing an isometry between subspaces of tracial $L^p$-spaces at a single matrix size forces it to be isometric at all sizes. Write $n_p$ for the least such size, with value $\infty$ if none exists.

\begin{introthm}
For $0<p<\infty$ we have
\[
 n_p=\begin{cases}
 [m/2]+1&\text{if }p=2m,\ m=1,2,\ldots,\\
 \infty&\text{otherwise}.
 \end{cases}
\]
For each $n\geq1$ there is a unital linear map between $2$-dimensional subspaces of a finite tracial von Neumann algebra preserving the $L^p$-norm at size $n$ for every $p$, and failing at some larger size for each $p$ outside the even integers.
\end{introthm}

For $p<1$ we use the quasi-norm convention. We will also consider the translated test, where one adds the identity before taking the norm.

The paper is organized as follows. In Sections 1 and 2 we discuss free transport and the volume form. In Sections 3 and 4 we prescribe the quantum group and study the size of the frames. In Sections 5 and 6 we deal with easy quantum groups and return words. In Sections 7 and 8 we study the higher hyperoctahedral series and the least order of a single cumulant. In Section 9 we discuss matrix pencils, and in Section 10 we apply the results to isometries of $L^p$-spaces.

\medskip
\noindent{\em Acknowledgments.} We thank Claude for a careful reading of the manuscript, for the computations on return words and matrix pencils, and for suggesting the question of sharpness with fewer variables.

\section{Semicircular systems and free transport}

A classical Gaussian vector is usually defined by asking that all its real linear combinations be Gaussian. With mean zero and covariance $1_N$ we can read the entire characteristic function on lines, by writing
\[
 E\left(\exp(i\langle \xi,x\rangle)\right)=e^{-\|\xi\|^2/2}.
\]
In particular we recover the independence of the coordinates. This is the simplest instance of the Cram\'er-Wold theorem \cite{cw}.

Let us try to do the same in free probability. We use a $C^*$-algebra with a faithful tracial expectation $E$, and self-adjoint variables $x_1,\ldots,x_N$. The joint law consists of all the numbers
\[
 M_k(i_1,\ldots,i_k)=E(x_{i_1}\ldots x_{i_k}).
\]
We regard $M_k$ as a multilinear form on $H=\mathbb C^N$. Thus with $x(\xi)=\sum_i \xi_i x_i$ we have $M_k(\xi_1,\ldots,\xi_k)=E(x(\xi_1)\ldots x(\xi_k))$. We will also use $\xi\cdot x$ for $x(\xi)$. The law of $x(\xi)$ for every real $\xi$ gives, by polarization, precisely the symmetrizations of the forms $M_k$. For instance in degree $3$ the trace leaves us with the $2$ numbers
\[
 E(x_1x_2x_3),\qquad E(x_1x_3x_2).
\]
They are conjugate, and the coefficient of $\xi_1\xi_2\xi_3$ only gives $6$ times the real part of the first one.

Voiculescu \cite{vclt} obtained the semicircle law in the free central limit theorem. In his work on free product factors he introduced semicircular systems \cite{vsemi}. In this terminology the variables of a semicircular system are free. We will impose this requirement on the projections of a family.

The standard semicircle has density $(2\pi)^{-1}\sqrt{4-t^2}$ on $[-2,2]$. We write $y=(y_1,\ldots,y_N)$ for free variables with this law, and $\mathcal A_N=C^*(y_1,\ldots,y_N)$, with the faithful trace. By the free Wick formula, for real vectors we have
\[
 E(y(\xi_1)\ldots y(\xi_k))=
 \sum_{\pi\in NC_2(k)}\prod_{\{a,b\}\in \pi}\langle \xi_a,\xi_b\rangle ,
\]
where $NC_2(k)$ consists of the noncrossing pairings of $1,\ldots,k$. In particular orthonormal changes of variables preserve the law.

There is a useful realization of this formula on the full Fock space \cite{vsemi}. With $H=\mathbb C^N$ put
\[
 F(H)=\mathbb C\Omega\oplus\bigoplus_{k\geq1} H^{\otimes k},\qquad
 l_i v=e_i\otimes v,\qquad y_i=l_i+l_i^*,
\]
with $l_i\Omega=e_i$. We take $E(a)=\langle a\Omega,\Omega\rangle$. Reading a product from right to left, $l_i$ adds a letter and $l_i^*$ removes the last letter added, provided its index is $i$. To return to $\Omega$ we must pair all the letters in this order. This gives exactly the noncrossing pairings above.

The von Neumann algebra generated by $y_1,\ldots,y_N$ is the free group factor $L(F_N)$. Indeed each diffuse abelian algebra generated by one $y_i$ can be identified with $L(\mathbb Z)$ and we take the free product of these identifications. The recent work of OpenAI \cite{openai} gives $L(F_2)\simeq L(F_3)$. Taking free products with $L(\mathbb Z)$ gives the same conclusion for consecutive finite ranks. Shlyakhtenko \cite{shl} proved the corresponding isomorphism result for the semicircular $C^*$-algebras. Thus for $N\geq2$ we have
\[
 \mathcal A_N\simeq\mathcal A_2,\qquad L(F_N)\simeq L(F_2).
\]
Our proofs are independent of these isomorphisms. Here the index $N$ records the number of generators. Their linear span, its projections and the quantum group acting on it are part of our problem.

That all the scalar projections can agree with this model without freeness was observed by Bose, Dey and Ejsmont \cite{bde}. A tracial example, due to Lehner and Szpojankowski \cite{ls}, is
\[
 x_1=a,\qquad x_2=\frac{i}{\sqrt2}(ab-ba),
\]
with $a$ standard semicircular and $b$ a symmetric Bernoulli variable free from $a$. All the unit linear combinations have the standard semicircle law, although $E(x_1^2 x_2^2)=3/2$. For a general free additive convolution formula involving such commutators see Popa and Szpojankowski \cite{ps}. We will require the variables to generate $\mathcal A_N$ itself and will ask for several projections at once.

\begin{defn}
A real $s$-frame in dimension $N$ is a matrix $P\in M_{s\times N}(\mathbb R)$ with $PP^t=1_s$. We say that $x$ is semicircular on the $s$-frames if
\[
 Px=\left(\sum_iP_{ai}x_i\right)_{1\leq a\leq s}
\]
is a free standard semicircular family for every such $P$.
\end{defn}

It suffices to check one orthonormal basis of each $s$-plane. By completing frames we get the same conclusion for all smaller sizes, and any $s$ real linear combinations have the same joint law as the corresponding combinations of $y$. We always assume $N\geq2$, and use the normalization $E(x_i)=0$, $E(x_ix_j)=\delta_{ij}$, which already follows from the condition on lines by traciality.

We recall the free cumulants, following Nica and Speicher \cite{ns}. A partition is noncrossing if there are no $a<b<c<e$ with $a,c$ in one block and $b,e$ in another. Let $NC(k)$ be the set of such partitions. The formula
\[
 M_k(\xi_1,\ldots,\xi_k)=
 \sum_{\pi\in NC(k)}\prod_{B\in \pi}K_{|B|}(\xi_i\mid i\in B)
\]
defines $K_k$ by induction, with the arguments on each block read in increasing order. The term from the one-block partition is $K_k$ itself. The free standard semicircular family has only $K_2$, given by the bilinear extension of the real scalar product.

\begin{prop}\label{test}
Let $w_k$ be the adjoint vector of $K_k$, so $K_k(\xi)=\langle \xi,w_k\rangle$ on $H^{\otimes k}$, with scalar products linear on the left. Then $x$ is semicircular on the $s$-frames exactly when
\[
 P^{\otimes k}w_k=0
\]
for all $k\geq3$ and all real $s$-frames $P$.
\end{prop}
\begin{proof}
By multilinearity the adjoint vectors for $Px$ are $P^{\otimes k}w_k$, since $P$ is real. Its covariance is $PP^t=1_s$. The moment formula now gives both implications.
\end{proof}

For the full frame $s=N$ this just says that every higher cumulant vanishes. For a smaller frame the main difficulty is to find nonzero tensors passing the test and to realize them by a positive tracial law.

Which symmetries should we ask for? An ordinary rotation $g$ acts on the arguments of the forms $M_k$ by $g^{\otimes k}$. The same equations make sense for a matrix of noncommuting coordinates, provided we keep their order.

We use the free orthogonal quantum group $O_N^+$ of Wang \cite{wang}, with coordinates $u_{ij}=u_{ij}^*$ subject to $uu^t=u^tu=1_N$ and with comultiplication $\Delta u_{ij}=\sum_a u_{ia}\otimes u_{aj}$. We work with compact matrix quantum subgroups, and use the same letter $u$ for the fundamental matrix of a subgroup $G$. Set
\[
 Fix_G(k)=\{\xi\in H^{\otimes k}\mid u^{\otimes k}(\xi\otimes1)=\xi\otimes1\}.
\]
The matrix coefficients of $u^{\otimes k}$ are the ordered products $u_{i_1j_1}\ldots u_{i_kj_k}$. We use Woronowicz's Tannaka-Krein duality \cite{tk}. In the orthogonal case it says in particular that the full list of these fixed spaces determines the subgroup, since one can bend input legs to output legs with nested cups.

\begin{defn}
The quantum symmetry group $G_x$ of $x$ is the largest compact quantum subgroup of $O_N^+$ preserving all the ordered joint moments under
\[
 x_i\to\sum_j x_j\otimes u_{ji}.
\]
Equivalently we require $M_ku^{\otimes k}=M_k$ for every $k$, regarding $M_k$ as a row vector.
\end{defn}

The group exists by imposing the indicated intertwiner relations, or by taking the rigid tensor category they generate together with the cup $T=\sum_i e_i\otimes e_i$. We are specifying symmetries of a particular tuple. The same tracial algebra can have many generating tuples with different quantum symmetry groups.

For infinite sequences, Curran \cite{cur} characterizes invariance under free orthogonal transformations in terms of semicircular systems over the invariant algebra. See also \cite{defin} for de Finetti theorems for easy quantum groups. Our question concerns a finite tuple. We want to prescribe its largest symmetry group together with the scalar laws of its projections.

\begin{prop}\label{law}
We have $G\subset G_x$ if and only if $w_k\in Fix_G(k)$ for every $k\geq3$. In particular $G_y=O_N^+$.
\end{prop}
\begin{proof}
A form is invariant exactly when its adjoint vector is fixed, by unitarity. Products of invariant forms along a noncrossing partition are invariant, since we can successively remove interval blocks. Starting with the mean and the covariance, induction in the moment formula gives the equivalence. For $y$ there are no higher conditions.
\end{proof}

Let $\rho$ move the first tensor factor to the last position, and put
\[
 \Theta\left(\sum_{i_1\ldots i_k}a_{i_1\ldots i_k}e_{i_1}\otimes\ldots\otimes e_{i_k}\right)
 =\sum_{i_1\ldots i_k}\bar a_{i_1\ldots i_k}e_{i_k}\otimes\ldots\otimes e_{i_1}.
\]
The fixed spaces are stable under $\rho$ by bending with the cup and cap, and under $\Theta$ by taking adjoints in the fixed vector equation. For a tracial law of self-adjoint variables we have the stronger conditions $\rho w_k=\Theta w_k=w_k$. Indeed the corresponding identities hold for moments and pass to cumulants by induction, since noncrossing partitions are stable under rotations and reflections.

Here is the analytic input we use. Free transport, as developed by Guionnet and Shlyakhtenko \cite{gs}, produces new generators of the semicircular algebra. The cumulant version in \cite{sparse} takes an existing law as input. For prescribing a symmetry we need to start earlier, with formal multilinear forms. We recall the finite dimensional result of \cite{transport}.

Cut the circular list of $k$ indices of $K_k$ into $2$ nonempty intervals. Use one as row indices and the other as column indices and take the operator norm of the resulting matrix. Write $\gamma(K_k)$ for the maximum over such cuts and put
\[
 M=\sum_{k\geq3}16^{k-2}\gamma(K_k).
\]
The norm $\gamma$ is unchanged by an orthogonal change of basis. Given the first $2$ cumulants as above and cyclic, conjugate reversal invariant tensors with $M\leq1/400$, the transport theorem realizes them by self-adjoint generators $x$ of $\mathcal A_N$ with
\[
 \|x(\xi)-y(\xi)\|\leq800 M\|\xi\|_2.
\]
In particular we can scale any countable list of prescribed tensors in distinct degrees by strictly positive constants so as to obtain positivity and generation, with $M$ arbitrarily small. For instance we can make the contribution of the $j$-th tensor at most $\delta 2^{-j}$.

There are 2 useful choices in this construction. We can move all the variables at once, or we can keep a subspace of the variables fixed. We use the first choice to realize $x$ inside $\mathcal A_N$. With this choice the standard action
\[
 y_i\to\sum_j y_j\otimes u_{ji}
\]
of $G_x$ carries $x_i$ to $\sum_jx_j\otimes u_{ji}$, by equivariance of the transport in \cite{transport}. The second choice gives the following result.

\begin{prop}\label{auto}
Let $x$ be the generators obtained by moving all the variables as above. Suppose $Px$ is free standard semicircular for a real frame $P$, and put $Q=P^tP$. There is a trace preserving automorphism $\alpha_Q$ of $\mathcal A_N$ such that
\[
 \alpha_Q((Px)_a)=(Py)_a,\qquad
 \|\alpha_Q(x(\xi))-y(\xi)\|\leq800M\|(1-Q)\xi\|_2
\]
for every row $a$ and every $\xi\in\mathbb C^N$. It intertwines the standard action of every quantum subgroup of $G_x$ satisfying $uQ=Qu$. We can choose $\alpha_Q$ continuously in $Q$ for the pointwise norm topology.
\end{prop}
\begin{proof}
Complete $P$ to an orthogonal matrix and apply the relative transport of \cite{transport}, keeping the first rows corresponding to $P$. In the original coordinates put $D_t=Q+t(1-Q)$. The mean and covariance stay fixed and the higher cumulants along the path are
\[
 K_k(t)=K_kD_t^{\otimes k},\qquad 0\leq t\leq1 .
\]
At $t=0$ these vanish by the hypothesis. Thus the transport from $1$ to $0$, with the letters at $0$ identified with $y$, is an automorphism of $\mathcal A_N$. The letters on the range of $Q$ are stationary. The same equivariance argument applies since $u$ preserves both summands. We also obtain a normal extension to $L(F_N)$.

The ordered integral estimate of \cite{transport} uses the same decrease of radius from $9$ to $5$ for every choice of fixed letters. Applied to the moving part it gives the error bound
\[
 9\sum_{l\geq1}(99eM/4)^l\|(1-Q)\xi\|_2
 \leq800M\|(1-Q)\xi\|_2 .
\]
For continuity we work in the original coordinates. The velocity recursion in \cite{transport} starts in degree $m\geq2$ with
\[
 K_{m+1}((1-Q)\xi,D_t\eta_m,\ldots,D_t\eta_1).
\]
Its finite truncations use only contractions, adjoints and sums of tensors continuous in $(Q,t)$. In particular no choice of completing rows enters these formulas. Since $\|D_t\|\leq1$, the bound $16M(4/5)^j$ for the terms left after $j$ steps and the summable bounds for the degree truncations in \cite{transport} are uniform in $Q,t$. Hence each ordered integral depends continuously on $Q$. The geometric estimate above gives uniform convergence on generators, and polynomial approximation gives pointwise norm continuity on the algebra.
\end{proof}

The automorphism may depend on the plane. If one automorphism worked on all lines, it would carry the full tuple to $y$, forcing freeness.

\section{The volume form}

Let us start with $3$ self-adjoint variables $x_1,x_2,x_3$. With $\varepsilon_{123}=1$ and $\varepsilon$ alternating, take zero means, identity covariance and
\[
 K_3(\xi,\eta,\zeta)=\lambda i\det(\xi,\eta,\zeta),\qquad K_n=0\quad(n\geq4),
\]
where $\lambda$ is real. A cyclic permutation of the columns leaves the determinant unchanged. Reading the columns backwards changes its sign, as does conjugating the coefficient $\lambda i$. In a cut of $\varepsilon$ with one index against $2$, the $3$ rows are orthogonal of length $\sqrt2$. Thus we can apply the transport theorem of \cite{transport} as soon as
\[
 16\sqrt2|\lambda|\leq1/400.
\]
We obtain generators $x_1,x_2,x_3$ of $\mathcal A_3$. On any plane the determinant vanishes, so that for any orthonormal basis $\xi,\eta$ of the plane the variables $\xi\cdot x,\eta\cdot x$ are free standard semicircular. On the other hand
\[
 E(x_1x_2x_3)=\lambda i,\qquad
 E(x_3x_2x_1)=-\lambda i.
\]
In particular the law distinguishes the $2$ orientations as soon as $\lambda\ne0$.

Why is the quantum symmetry group classical in this example? We give the argument in arbitrary dimension. Write $H=\mathbb C^N$ and denote by $\varepsilon$ the volume tensor, with $\varepsilon_{1\ldots N}=1$.

\begin{lem}
For $N\geq2$ the largest compact quantum subgroup of $O_N^+$ fixing $\varepsilon$ is $SO_N$.
\end{lem}
\begin{proof}
Bend the first $2$ legs of $\varepsilon$ using nested cups. This gives an intertwiner $B:H^{\otimes2}\to H^{\otimes(N-2)}$ given by
\[
 B(e_i\otimes e_j)=
 \sum_{a_3\ldots a_N}\varepsilon_{ji a_3\ldots a_N}
 e_{a_3}\otimes\ldots\otimes e_{a_N}.
\]
For $i\ne j$ the remaining indices run over the $(N-2)!$ orderings of the complement. Interchanging $i,j$ changes the sign, and different unordered pairs give orthogonal vectors. Hence
\[
 B^*B=(N-2)!(1-\Sigma),\qquad
 \Sigma(e_i\otimes e_j)=e_j\otimes e_i .
\]
Thus the flip is an intertwiner. Writing out this relation gives commutation of all the matrix entries. For an ordinary orthogonal matrix the action on the volume tensor is multiplication by the determinant, giving the result.
\end{proof}

This proves our assertion about the $3$ variables. In dimension $4$ a difficulty appears. Cycling the columns of a determinant changes its sign, whereas a tracial cumulant has to be cyclic. What is the least moment order at which we can detect the orientation?

\begin{thm}\label{volume}
For $N\geq2$ the least degree in which a cyclic tensor fixed by $SO_N$ can fail to be fixed by $O_N$ is
\[
 n(N)=
 \begin{cases}
 6&\text{for }N=2,\\
 N&\text{for }N\text{ odd},\\
 N+2&\text{for }N\geq4\text{ even}.
 \end{cases}
\]
There are self-adjoint generators of $\mathcal A_N$, arbitrarily close in norm to the standard ones, with quantum symmetry group $SO_N$ and with a free standard semicircular family on every proper real orthonormal frame. We can take a single nonzero higher cumulant, of order $n(N)$.
\end{thm}
\begin{proof}
First take a cyclic tensor fixed by $SO_N$ and subtract its image under the reflection changing the sign of the first coordinate. If the difference is nonzero it transforms under $O_N$ by the determinant, since $SO_N$ has index $2$. Applying the individual changes of sign shows that each index must occur an odd number of times in every word with nonzero coefficient. Thus the degree is at least $N$ and has the parity of $N$. In degree $N$ the permutation matrices force the tensor to be a multiple of $\varepsilon$. This is impossible for even $N$ by cyclicity.

For $N=2$ put
\[
 a=(e_1+i e_2)/\sqrt2,\qquad b=(e_1-i e_2)/\sqrt2 .
\]
The rotations have opposite weights on $a,b$. Thus the fixed words in these letters have equally many copies of each. In degree $4$ there are just $2$ such words up to rotation, namely $aabb$ and $abab$, where juxtaposition denotes tensor product. Interchanging $a,b$ preserves both cyclic orbits. This interchange is a reflection, so every cyclic invariant in degree $4$ is still fixed by $O_2$.

For the converse we will construct a cyclic vector $w$ fixed by conjugate reversal $\Theta$, having stabilizer $SO_N$ in $O_N^+$ and killed by every proper frame. For odd $N$ we can simply take
\[
 w=(-i)^{(N-1)/2}\varepsilon .
\]
Indeed reversal has sign $(-1)^{(N-1)/2}$ and a cyclic rotation has sign $1$. Every map of rank less than $N$ kills the volume tensor on taking its $N$-th tensor power.

Write $C$ for the sum of all cyclic rotations in the degree under consideration, and put $T=\sum_i e_i\otimes e_i$. For even $N\geq4$ take
\[
 w=(-i)^{N/2} C(T\otimes\varepsilon).
\]
Reversal moves $T$ to the other end and contributes the sign $(-1)^{N/2}$ from $\varepsilon$, so $\Theta w=w$. Every summand is fixed by $SO_N$ and killed by a proper frame. To recover the volume tensor we have
\[
 (T^*\otimes1^{\otimes N})C(T\otimes\varepsilon)=(N-2)\varepsilon .
\]
Indeed the pair in positions $1,2$ gives $N\varepsilon$. The pairs in positions $2,3$ and $N+2,1$ each give $-\varepsilon$ by a cyclic shift of the $N$ volume indices. All other terms identify $2$ indices of the volume tensor. Since this contraction is available for every orthogonal quantum group, the lemma gives the desired stabilizer.

At $N=2$ the above contraction gives zero. With $a,b$ as before take instead
\[
 w=C(aababb-bbabaa).
\]
The $2$ words are interchanged both by reversal and by conjugation. They are fixed by rotations of the plane and agree after projection onto any line. Since $T^*$ pairs $a$ with $b$ in either order and kills $aa,bb$, we have
\[
 (T^*\otimes T^*\otimes1^{\otimes2})C(aababb)=ba+2ab .
\]
Indeed the surviving rotations start at positions $2,4,6$. Subtracting the same formula with $a,b$ interchanged gives $ab-ba=-i\varepsilon$. Once again the lemma applies.

Finally prescribe $K_{n(N)}=\lambda\bar w$ with $\lambda$ real and nonzero, setting all other higher cumulants to zero. Use zero means and identity covariance. For sufficiently small $|\lambda|$ the transport theorem gives the required generators, with norm errors tending to zero with $\lambda$. The adjoint vector of the only higher cumulant is $\lambda w$, giving exactly the stated symmetry. On a proper frame only the covariance survives, as claimed.
\end{proof}

For instance, in dimension $4$ we can read the orientation by inserting a sum of squares in front of the product of our $4$ variables. We obtain
\[
 E\left((x_1^2+x_2^2+x_3^2+x_4^2)x_1x_2x_3x_4\right)=-2\lambda .
\]
Indeed each index occurs an odd number of times, so all pairing terms vanish. What remains is precisely the contraction in the proof, with the factor $(-i)^2=-1$. Interchanging the last $2$ variables changes the sign, while all moments of order at most $5$ agree with those of a free standard semicircular family.

\section{Prescribing the quantum group by cyclic tensors}

To prescribe a quantum group we would like to use its fixed vectors as free cumulants. A fixed vector need not be cyclic, and averaging its rotations can give $0$. We first add a few strings so that we can recover the vector after averaging.

Put $H=\mathbb C^N$, with $N\geq2$. We use the usual unnormalized tensors of pairings. In particular the rainbow on $2r$ points is
\[
 R_r=\sum_{i_1\ldots i_r}e_{i_1}\otimes\ldots\otimes e_{i_r}
           \otimes e_{i_r}\otimes\ldots\otimes e_{i_1}.
\]
Write $T=R_1$. Given $k\geq1$ and $r\geq2$, let $\pi,\nu$ be the noncrossing pairings on $4r$ points with respective tensors $A,B$ given by
\[
 A=R_r\otimes R_r,\qquad B=T^{\otimes 2r},\qquad n=k+4r.
\]
Here are $\pi,\nu$ for $r=3$, omitting the $k$ positions of the initial vector.
\[
\begin{tikzpicture}[x=4.8mm,y=5mm,baseline=-.5ex,thick]
 \foreach \h/\name/\tone in {0/\pi/blue,15/\nu/brown}{
  \node[\tone] at (\h-1.15,.42) {$\name$};
  \foreach \i in {0,...,11} \fill[ink] (\h+\i,0) circle (1.45pt);
 }
 \foreach \i in {0,6}{
  \foreach \j in {0,1,2}{
   \draw[blue] (\i+\j,0) .. controls +(0,{2.4-.92*\j}) and +(0,{2.4-.92*\j}) .. (\i+5-\j,0);
  }
 }
 \foreach \i in {15,17,...,25} \draw[brown] (\i,0) .. controls +(0,.56) and +(0,.56) .. (\i+1,0);
\end{tikzpicture}
\]
The $2$ pictures have the same number of strings. Their difference cancels the contribution on each line. We will distinguish the rotations of the first picture by using $2$ letters of the alphabet.

\begin{lem}\label{encode}
Suppose either $r\geq4$ with $1\leq k\leq2r+1$, or $r\in\{2,3\}$ with $1\leq k<r$. The map
\[
 \Phi_r f=\sum_{j=0}^{n-1}\rho^j\big(f\otimes(A-B)\big),\qquad f\in H^{\otimes k},
\]
is injective, has cyclic values and commutes with the conjugate reversal $\Theta$. Its values are orthogonal to $\xi^{\otimes n}$ for every real $\xi$. We have
\[
 \Phi_r f\in Fix_G(n)\quad\Longleftrightarrow\quad f\in Fix_G(k)
\]
for every compact quantum subgroup $G\subset O_N^+$. Injectivity fails at $k=2r+2$.
\end{lem}
\begin{proof}
Both pairings give $\|\xi\|^{4r}$ on a constant real input. Reversal preserves $A,B$ and interchanges the $2$ factors of $f\otimes(A-B)$ after reversing them. This interchange is a rotation in the cyclic sum. Invariance of $f$ implies invariance of $\Phi_r f$ by tensoring with fixed vectors and rotating.

Put $m=2r$ and suppose $\Phi_r f=0$. In a circular word of length $k+2m$, the tensor $A$ tests for $2$ consecutive palindromes of length $m$, and $B$ tests for $m$ consecutive pairs of equal letters. The contribution in either case is the coefficient of $f$ on the remaining word, taken with the corresponding sign.

For $r\geq4$ take distinct letters $a,b$. Let $V$ consist of the first $r$ letters of $abab\ldots$ and let $\widehat V$ be its reverse. We use the $4$ palindromes of length $m$ given by
\[
 V\widehat V,\qquad aba^{m-4}ba,
 \qquad\text{and the same words with $a,b$ interchanged}.
\]
None of them has a proper nonempty palindromic prefix or suffix of even length. Indeed the only equal neighbors in the first word are at the center, while a palindromic prefix of length at least $2$ in the second word must end in $ba$, which occurs only at lengths $3,m$.

Let $U$ be a word of length $k$, and $Q,R$ distinct among these palindromes. In the circular word $UQR$ no block can contribute to $B$. Indeed the second and next to last letters of both $Q,R$ differ from both neighbors. The gap of length $k\leq m+1$ cannot contain all $4$ of them.

The only palindromes of length $m$ inside $QR$ are $Q,R$. Indeed, starting $j$ places into $Q$, with $0<j<r$, would force its last $m-2j$ letters to be a palindrome. For $r<j<m$ we argue by reversal, and $j=r$ would give $Q=R$.

If $2$ consecutive palindromes of length $m$ both meet $U$, their common boundary lies inside $U$, since the gap on the other side has length $k$. Neither palindrome can be contained strictly inside $U$ while leaving a letter on each side, since $k\leq m+1$. They divide $U$ into $2$ pieces. Neither piece can have length $j<r$, since deleting $j$ letters at each end of the corresponding palindrome would leave a proper nonempty palindromic suffix of $R$ or prefix of $Q$. Thus $k\geq m$. A first piece of length $r$ must be the first half of $R$, whereas a first piece of length $r+1$ starts with $2$ equal letters followed by the first $r-1$ letters of $R$. These possibilities are exclusive, since the first $2$ letters of $R$ differ. The same holds by reversal for the last piece and $Q$. One piece has length $r$ and determines its entire palindrome. The other specifies at least the initial or final letter, leaving at most $2$ possibilities. We avoid these at most $2$ ordered pairs $(Q,R)$.

Consequently, besides $QR$ we have only to consider the block before $Q$ and the block after $R$. For $k<m$ we can choose $Q,R$ with
\[
 Q_{m-k}\ne U_1,\qquad R_{k+1}\ne U_k ,
\]
using one palindrome of each kind and interchanging $a,b$ independently. Both blocks have distinct endpoints, and hence $f_U=0$.

For $k=m$ the block in either of those positions is $U$ itself. Thus
\[
 0=f_U+1_{\{U\text{ palindrome}\}}(f_Q+f_R).
\]
For palindromic $U$ no ordered pair is excluded, since its ends would force $Q=R$. Taking $U=Q$ and $U=R$ we get $f_Q=f_R=0$ and then $f_U=0$ in general.

Finally let $k=m+1$, and denote the prefix and suffix of $U$ of length $m$ by $P,S$. We have
\[
 0=f_U+1_{\{P\text{ palindrome}\}}f_{U_kQ}
       +1_{\{S\text{ palindrome}\}}f_{RU_1}.
\]
If both $P,S$ are palindromes then $U$ has period $2$, and since $m$ is even it is constant. Thus for each letter $c$ and each palindrome $P\ne c^m$ of length $m$, using $U=Pc,cP$ gives
\[
 f_{Pc}=-f_{cQ},\qquad f_{cP}=-f_{Rc}.
\]
Here $Q$ in the first equality and $R$ in the second can be prescribed, since we have to avoid at most $2$ ordered pairs. Hence $f_{Pc}=-f_{cP}=x_c$ is independent of $P$. If neither end is palindromic we already have $f_U=0$. The constant words give $f_{c^{m+1}}=0$. We conclude that
\[
 f=R_r\otimes x-x\otimes R_r,\qquad x=\sum_c x_ce_c .
\]
The cyclic sum of $f\otimes A$ vanishes because $A=R_r\otimes R_r$. Choose $b\ne c$ and form the first kind of palindrome $Q$ from the alternating string beginning with $b,c$. On the word $Qcb^{2m}$ a block contributing to $B$ must avoid $c$ and the second letter of $Q$, as both differ from both neighbors. The only choices are the run of $2m$ letters $b$ and its shift by one place into $Q$. The first leaves $Qc$ and gives $x_c$. The second leaves $Q_2\ldots Q_mcb$. Neither its prefix nor its suffix of length $m$ is a palindrome, since their middle pairs are $Q_{r+1}Q_{r+2}$ and $Q_{r+2}Q_{r+3}$, respectively. Both pairs have distinct letters. Thus $x_c=0$ for every $c$.

For $r=2,3$ and $k<r$ take respectively $(Q,R)=(abba,baab)$ and $(abaaba,babbab)$. Again these are distinct palindromes without shorter even palindromic ends. The block before $Q$ or after $R$ would force such an end of length $m-2k$ in $R$ or $Q$. For $r=3$ the second letters of $Q,R$ are isolated, and for $r=2$ the $2$ letters at their junction are isolated. The gap cannot contain both, so $B$ gives nothing and we again have $f_U=0$.

Since $\Phi_r^*$ takes fixed vectors to fixed vectors by rotation and contraction, $\Phi_r^*\Phi_r$ preserves $Fix_G(k)$. This operator is invertible, so its inverse preserves the same finite dimensional space. Applying $(\Phi_r^*\Phi_r)^{-1}\Phi_r^*$ gives the converse.

At $k=2r+2$ take $f=R_r\otimes T-T\otimes R_r$. This is nonzero and both cyclic sums vanish, since $A,B$ are tensor powers of $R_r,T$ respectively.
\end{proof}

There is an observation that we will use for higher dimensional projections. If a matrix $P$ satisfies $P^{\otimes k}f=0$, then $P^{\otimes n}\Phi_r f=0$, since applying the same matrix on each leg commutes with rotation.

Suppose we want a free semicircular family on every line. The cyclic sum in Lemma~\ref{encode} takes care of this. For larger frames we must arrange that each tensor vanishes on the frame before taking its cyclic sum. It turns out that we need just one invariant tensor with this property, regardless of the number of equations defining the group.

\begin{thm}\label{realize}
Let $G\subset O_N^+$ be a compact quantum subgroup and let $1\leq s<N$. The following conditions are equivalent.
\begin{enumerate}
\item There is a nonfree self-adjoint family with quantum symmetry group $G$ which is semicircular on the $s$-frames.
\item In some degree $l\geq1$ there is a vector $0\ne w\in Fix_G(l)$ such that
\[
 P^{\otimes l}w=0
\]
for every real $s$-frame $P$.
\end{enumerate}
When these hold, for any $m$ and $\varepsilon>0$ we can take generators $x$ of $\mathcal A_N$ agreeing in all joint moments through order $m$ with $y$ and satisfying
\[
 \left\|\sum_i \xi_i(x_i-y_i)\right\|\leq\varepsilon\|\xi\|_2
\]
for every $\xi\in\mathbb C^N$. For each such frame there is a trace preserving automorphism carrying $Px$ to $Py$ coordinate by coordinate.
\end{thm}
\begin{proof}
Since each coordinate is standard semicircular, nonfreeness means that some higher cumulant is nonzero. Its adjoint vector gives the required $w$ by Propositions~\ref{test} and~\ref{law}.

Conversely, fix $w$ as in the statement. In every positive degree choose a basis of $Fix_G(k)$ and list the resulting vectors as $b_1,b_2,\ldots$ in all degrees together. For each of them consider
\[
 v_j=b_j\otimes w\otimes\Theta w .
\]
This vector is fixed by $G$ and killed by each frame. Moreover these vectors define the same group as the $b_j$. Indeed contracting the last $2l$ legs with the rainbow $R_l^*$ gives $\|w\|^2b_j$, and this contraction is available for every orthogonal quantum group.

The vectors $v_j$ need not be fixed by $\Theta$. Replace each one by its $2$ parts
\[
 \frac{v_j+\Theta v_j}{2},\qquad \frac{v_j-\Theta v_j}{2i}
\]
and discard zeros. The new vectors are still fixed by $G$ and killed by each frame, since the matrices of the frames are real. Fixing both parts recovers $v_j$. Denote the new list by $f_j$, with $f_j$ of degree $k_j$.

By Lemma~\ref{encode} choose $r_j$ large enough to have the conclusions of the lemma and to make $n_j=k_j+4r_j$ strictly increasing, starting above $\max(m,2)$. Put
\[
 K_{n_j}=\lambda_j(\Phi_{r_j}f_j)^*,\qquad
 K_k=0\quad(k\geq3,\ k\notin\{n_j\}).
\]
Here the star denotes the linear form associated to a vector. Take $K_1=0$ and $K_2$ the usual covariance. All required cyclic and reality conditions hold, and we can choose $\lambda_j>0$ with
\[
 16^{n_j-2}\gamma(K_{n_j})\leq 2^{-j}\min(1/400,\varepsilon/800).
\]
The transport theorem of \cite{transport} gives $x$ with the claimed bound and generation. We have agreement of the first $m$ moments by the moment-cumulant formula. The system is nonfree by injectivity of $\Phi_{r_j}$. Its restrictions have the required laws by Proposition~\ref{test}, and the assertion about automorphisms follows from Proposition~\ref{auto}.

Finally $G$ fixes every adjoint cumulant vector. Conversely any quantum symmetry fixes every $\Phi_{r_j}f_j$, hence every $f_j$ by Lemma~\ref{encode}. This recovers all the $b_j$. Tannaka-Krein duality now gives $G_x=G$.
\end{proof}

There is a universal choice of $w$ when $s=1$, namely $T\otimes T-R_2$. It is nonzero for $N\geq2$, and both pairings evaluate to the same number on a line. Thus the following quantity is always defined.

\begin{defn}
For $G\subset O_N^+$ let $f(G)$ be the largest $s$ for which a nonfree system of exact quantum symmetry $G$ can be semicircular on the $s$-frames. In particular
\[
 1\leq f(G)\leq N-1
\]
and we include $G=O_N^+$ in this convention.
\end{defn}

It is important here to allow a nonfree $O_N^+$-invariant tuple. Taking the standard generators would give no information about the restrictions of higher cumulants. The invariant tensor test also gives
\[
 G\subset L\subset O_N^+\quad\Longrightarrow\quad f(G)\geq f(L),
\]
since every vector fixed by $L$ is fixed by $G$. This uses the exact realization in the converse direction.

\begin{cor}\label{classical}
We can prescribe any compact quantum subgroup $G\subset O_N^+$ while keeping all unit real linear combinations standard semicircular. For every classical compact subgroup $G\subset O_N$ we have $f(G)=N-1$.
\end{cor}
\begin{proof}
The first assertion follows from the difference of the $2$ pairings above. For the second use the volume tensor twice. The vector $\varepsilon\otimes\varepsilon$ is fixed by $O_N$, since the square of the determinant is $1$. Every proper frame kills it because the volume form vanishes on a proper subspace.
\end{proof}

Taking $G=\{1\}$, we can therefore have the full free semicircular law on every hyperplane and no nontrivial quantum symmetry of the joint law. By putting the first nonzero higher cumulant sufficiently far out, we can make the distinction impossible to detect from any prescribed finite list of joint moments.

\section{Higher cumulants and frame sizes}

How many higher cumulants are needed to prescribe $G$? If finitely many suffice, we can do everything with one. The parity of its order is forced. Indeed $-I_N$ preserves any law having only even cumulants, and cannot preserve a law having a nonzero odd cumulant.

We say that $G$ is defined by finitely many tensors if it is the largest quantum subgroup of $O_N^+$ fixing a finite list of vectors in tensor powers of $H$. By bending the legs we could equivalently use finitely many intertwiners.

\begin{thm}\label{single}
Let $G\subset O_N^+$ and $1\leq s\leq f(G)$. A nonfree system as in Theorem~\ref{realize}, with exact symmetry $G$ and free standard semicircular law on every real orthonormal $s$-frame, can have finitely many nonzero cumulants if and only if $G$ is defined by finitely many tensors. In this case we can take
\[
 K_j=0\qquad(j\geq3,\ j\ne n),\qquad K_n\ne0
\]
for every sufficiently large even $n$ if $-I_N\in G$, and for every sufficiently large odd $n$ otherwise. We can make the generators arbitrarily close in norm to the standard ones.
\end{thm}
\begin{proof}
In one direction the adjoints of the higher cumulant forms give a finite defining list. Conversely, start with a finite defining list of nonzero vectors, adding $T$ if necessary to have a nonempty list.

When $-I_N\in G$ the degrees are all even. Otherwise there must be an odd vector $h$ in the list, since $-I_N$ fixes every even tensor. Keep the odd vectors and replace each even vector $v$ by $v\otimes h$. This does not change the quantum group, since we still have $h$ and can contract by $h^*$.

Choose any nonzero $w\in Fix_G(l)$ killed by the tensor power of every $s$-frame, as in Theorem~\ref{realize}. Append to each vector the factor
\[
 w\otimes\Theta w .
\]
Contraction by $R_l^*$ on these legs gives the scalar $\|w\|^2$, so the modified list still defines $G$. In particular we may keep this preassigned factor in every tensor product before reversal and cyclic averaging. Append copies of $T$ to make all degrees equal to some $k$. We can remove these too by contraction. Write $v_1,\ldots,v_m$ for the resulting vectors.

To distinguish the $m$ vectors inside a single tensor, orthonormalize $T\otimes T,R_2$ in this order, obtaining $a,b$. They are real, fixed by $O_N^+$ and unchanged by reversal. Put
\[
 q=\lceil\log_2(m+1)\rceil,\qquad t_0=a^{\otimes q}.
\]
Choose $t_1,\ldots,t_m$ among the other $2^q-1$ tensor words of length $q$ in $a,b$, without repetition. Then $t_0,\ldots,t_m$ are orthonormal and $\Theta t_j$ is orthogonal to $t_0$ for $j\geq1$. Put
\[
 F=\sum_{j=1}^m t_0\otimes v_j\otimes t_j,\qquad D=F+\Theta F .
\]
Contracting $D$ at its ends with $t_0^*,t_j^*$ gives exactly $v_j$, since the terms of $\Theta F$ are killed at the first end. Thus $D$ alone defines $G$. It is fixed by $\Theta$, and its restriction to every $s$-frame vanishes.

The degree of $D$ is $d=k+8q$. We can increase $d$ by $2$ by appending one more cup to each $v_j$. Thus every $n\geq3d+4$ of the required parity has the form
\[
 n=d'+4r,\qquad d'\in\{d,d+2\},\qquad 2r+1\geq d'.
\]
Indeed choose $d'\equiv n$ modulo $4$ and use $n>3d'-4$. Since $d\geq9$ we also have $r\geq4$. With $D$ of the chosen degree, take
\[
 K_n=\lambda(\Phi_rD)^*,\qquad \lambda>0,
\]
with zero means, identity covariance and no other higher cumulants. The lemma gives the exact group, and injectivity gives $K_n\ne0$. Taking $\lambda$ small, the transport argument of Theorem~\ref{realize} gives the required generators.
\end{proof}

It is useful to record the least order possible with one higher cumulant. For $1\leq s\leq f(G)$ let $d_s(G)$ be the least $k\geq3$ such that a nonfree system of exact symmetry $G$, semicircular on the $s$-frames, can have $K_k$ as its only nonzero higher cumulant. We put $d_s(G)=\infty$ when this is impossible. By scaling and transport we can equivalently minimize the degree of a nonzero cyclic tensor fixed by $\Theta$, killed by all these frames and having stabilizer $G$. Thus $d_s(G)$ is nondecreasing in $s$, and Theorem~\ref{volume} gives $d_s(SO_N)=n(N)$ for every $s<N$.

For a classical group we can always reduce to finitely many equations.

\begin{cor}
For every compact subgroup $G\subset O_N$ we can prescribe exact quantum symmetry $G$ and the free standard semicircular law on every proper frame with just one nonzero higher cumulant, of any sufficiently large order of the required parity.
\end{cor}
\begin{proof}
First impose the flip as an intertwiner. This forces the coefficients to commute. Inside $O_N$ the equations fixing all the invariant tensors are polynomial equations in $N^2$ real variables, taking real and imaginary parts. They define $G$ by Tannaka-Krein duality. By the Hilbert basis theorem a finite subcollection generates the same ideal. Retain the corresponding tensors and the flip. Now apply Theorem~\ref{single}, using $s=N-1$.
\end{proof}

For an easy quantum group the finite list can be taken to consist of partition vectors whenever such a list exists. Indeed expand each defining tensor in the spanning partition vectors of the corresponding fixed space. Fixing all vectors occurring in these finite sums is sufficient, and each is already fixed by $G$. This assertion concerns the concrete quantum group in dimension $N$. It does not require linear independence of the partition vectors.

We have to decide whether there is a nonzero invariant tensor killed by every $s$-frame. It would be easier to let the tensor depend on the frame. Surprisingly, we can do so, provided we keep the degree bounded.

\begin{thm}\label{growth}
Let $G\subset O_N^+$ and $1\leq s<N$. We have $f(G)\geq s$ if and only if there is a $k$ such that
\[
 P^{\otimes k}:Fix_G(k)\to(\mathbb C^s)^{\otimes k}
\]
fails to be injective for every real $s$-frame $P$. If $f(G)<s$, almost every $s$-frame gives an injection in every degree at once. In particular
\[
 f(G)\geq s\qquad\text{if}\qquad
 \limsup_{k\to\infty}(\dim Fix_G(k))^{1/k}>s .
\]
The same conclusion holds as soon as $\dim Fix_G(k)>s^k$ for a single $k$.
\end{thm}
\begin{proof}
One implication follows from Theorem~\ref{realize}. For the other, choose a basis $v_1,\ldots,v_m$ of the fixed space in a degree $k$ with the stated failure. Take the vector
\[
 w=\sum_{\sigma\in S_m}sgn(\sigma)
 v_{\sigma(1)}\otimes\ldots\otimes v_{\sigma(m)}.
\]
It is nonzero by linear independence. Each summand is fixed, since it is a tensor product of fixed vectors. In particular there is no need to have the flip as an intertwiner. Now $P^{\otimes km}w=0$ by dependence of the images, so Theorem~\ref{realize} applies.

If $f(G)<s$, in each degree there is a full rank minor for some $P$. Regard this minor as a polynomial on all real $s$ by $N$ matrices. Its zero set has Lebesgue measure zero. A matrix with independent standard Gaussian entries therefore works in every degree at once, by countable subadditivity. Orthonormalizing its rows preserves injectivity and gives the uniform distribution on frames. Finally the dimension of the target is $s^k$, which proves the last assertions.
\end{proof}

Write $\chi=\sum_i u_{ii}$ and use the reduced norm, that is, the norm in the Haar representation. With $E$ denoting Haar expectation, the average of $u^{\otimes k}$ is the projection onto $Fix_G(k)$. Taking traces gives
\[
 \dim Fix_G(k)=E(\chi^k),\qquad
 \lim_{m\to\infty}(\dim Fix_G(2m))^{1/(2m)}=\|\chi\|.
\]
Here we used self-adjointness of $\chi$ and faithfulness of the reduced Haar trace. Thus $f(G)\geq\lceil\|\chi\|\rceil-1$. In particular the value $N-1$ is automatic whenever $\|\chi\|=N$.

For a concrete example let $\Gamma$ be a discrete group generated by involutions $g_1,\ldots,g_N$, allowing repetitions and the identity. Take the group dual $\widehat\Gamma$ with $u=diag(g_1,\ldots,g_N)$. We have
\[
 Fix_{\widehat\Gamma}(k)=span\{e_{i_1}\otimes\ldots\otimes e_{i_k}
                       \mid g_{i_1}\ldots g_{i_k}=1\}.
\]
Thus we count returns in a Cayley graph. For instance with $2$ free involutions and all remaining generators trivial there are at most $2m+1$ possible products of length $m$. Any $2$ equal products give a return by reversing the second word. Cauchy-Schwarz gives
\[
 \dim Fix_{\widehat\Gamma}(2m)\geq N^{2m}/(2m+1).
\]
Here we can keep all proper frames free, although the group dual is nonclassical.

The same happens in an example where we really need infinitely many higher cumulants. We give the construction to distinguish the finite tensor condition from the number of variables.

\begin{prop}\label{lamps}
For each $N\geq3$ there exists a compact quantum subgroup $G\subset O_N^+$ with $f(G)=N-1$ such that every self-adjoint family with quantum symmetry group $G$ has infinitely many nonzero free cumulants.
\end{prop}
\begin{proof}
Use the reflections $b(j)=-j$, $c(j)=1-j$ of $\mathbb Z$ and write $D=\langle b,c\rangle$. Put
\[
 \Gamma=\left(\bigoplus_{j\in\mathbb Z}\mathbb Z_2\right)\rtimes D,
\]
with $D$ permuting the copies. Denote the lamp at $j$ by $a_j$. We use $a_0,b,c$ followed by $N-3$ identities, since $t=cb$ translates by one and $a_j=t^j a_0t^{-j}$.

For $R\geq1$ take all pairs $(\omega,g)$ with $\omega$ supported in $[-R,R]$ and $g(0)\in[-R,R]$. These form a finite set since there are $2$ possibilities for $g$ at each value of $g(0)$. Right multiplication by $a_0$ toggles the lamp at $g(0)$ and multiplication by $b$ leaves $g(0)$ unchanged. Multiplication by $c$ moves it by one. Thus the normalized indicators are almost invariant under every generator as $R\to\infty$. The sum of the right translations has norm $N$, and so does the sum of the left translations by inversion. This gives $f(\widehat\Gamma)=N-1$.

Now take any finite list of fixed vectors. Only finitely many words occur in their supports, each reading the identity in $\Gamma$. In evaluating these words only finitely many lamp positions are visited. Choose $L$ larger than their total diameter and change the lamp group to the group with generators $a_j$ and relations
\[
 a_j^2=1,\qquad a_i a_j=a_j a_i\quad (|i-j|\leq L).
\]
The action of $D$ still makes sense. In the new semidirect product all the listed words still read the identity, so the new group dual fixes the given list. But $a_0$ and $a_{L+1}$ no longer commute. Indeed killing all other lamp generators maps the lamp group onto the free product of $2$ copies of $\mathbb Z_2$. Thus the new group dual is strictly larger. No finite list defines $\widehat\Gamma$, proving the result by the cumulant description of the symmetry group.
\end{proof}

\section{Easy quantum groups}

Let us now compute frame sizes from partitions. We use the formalism of \cite{bs} and the orthogonal classification of Weber \cite{weber} and Raum and Weber \cite{rw}, in the notation of \cite{easy}. Label the blocks of a partition $\pi$ of $1,\ldots,k$ by distinct letters. Thus $aabb$ denotes the pairing joining $1,2$ and $3,4$. Put
\[
 \xi_\pi^{(N)}=\sum_{i_1\ldots i_k}\delta_\pi(i_1,\ldots,i_k)
                     e_{i_1}\otimes\ldots\otimes e_{i_k},
\]
where $\delta_\pi$ is $1$ for indices constant on each block and $0$ otherwise. Different blocks may have the same index. For instance
\[
 \xi_{aabb}^{(N)}=T\otimes T,\qquad
 \xi_{abba}^{(N)}=R_2,\qquad
 \xi_{aaaa}^{(N)}=\sum_i e_i^{\otimes4}.
\]
An orthogonal easy quantum group is specified by a category of partitions $\mathcal C$. We have
\[
 Fix_G(k)=span\{\xi_\pi^{(N)}\mid \pi\in\mathcal C(k)\}.
\]
In the one-row convention, categories contain the pair and are closed under juxtaposition, rotation, reflection and capping neighbors. For the $7$ free cases the lists are as follows. A parity restriction on pairs requires the $2$ positions to have opposite parities.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|l|l|}\hline
\rowcolor{heading}
\color{ink}\textbf{Group} & \color{ink}\textbf{Noncrossing blocks} & \color{ink}\textbf{Further conditions}\\ \hline
$O_N^+$ & Pairs & None\\
$B_N^+$ & Singletons and pairs & None\\
$B_N^{\prime+}$ & Singletons and pairs & Even length\\
$B_N^{\#+}$ & Singletons and pairs & Even length and parity on pairs\\
$H_N^+$ & Even sizes & None\\
$S_N^+$ & Arbitrary & None\\
$S_N^{\prime+}$ & Arbitrary & Even length\\ \hline
\end{tabular}
\end{center}

We recall why $2$ and $4$ occur in the independence results for the noncrossing categories. The argument will also explain our choice of frames.

\begin{lem}\label{independence}
For noncrossing pairings of $k$ points the vectors $\xi_\pi^{(N)}$ are independent for $N\geq2$. For all noncrossing partitions of $k$ points they are independent for $N\geq4$.
\end{lem}
\begin{proof}
It suffices to work at the indicated dimensions by coordinate projection. For pairings apply $e_1\to e_2$, $e_2\to-e_1$ on every even leg. Each string connects positions of opposite parities, so the resulting tensors use the alternating cup $e_1\otimes e_2-e_2\otimes e_1$, up to sign. Their first words in lexicographic order have a $1$ at the opening of each string and a $2$ at its closing. Such a word recovers the noncrossing pairing by closing the last open string. The first words are distinct, proving independence.

For the other assertion double each point into a left and a right point. Around each block of $\pi$ join the right point of a vertex to the left point of its cyclic successor. The resulting noncrossing pairing $\widetilde \pi$ determines $\pi$. For $\pi,\nu\in NC(k)$ the number of loops obtained by superposing the $2$ pairings is
\[
 |\widetilde \pi\vee\widetilde \nu|=k-|\pi|-|\nu|+2|\pi\vee \nu|,
\]
where bars count blocks and joins are taken among all partitions. Indeed draw the blocks on opposite sides of a circle and thicken them, with a strip through each of the $k$ points. The resulting planar surface has $|\pi|+|\nu|$ vertex discs, $k$ strips, $|\pi\vee \nu|$ connected components and the indicated loops as boundary. The formula follows by Euler characteristic. Consequently
\[
 \langle \xi_{\widetilde \pi}^{(2)},\xi_{\widetilde \nu}^{(2)}\rangle
 =2^{k/2-|\pi|}\langle\xi_\pi^{(4)},\xi_\nu^{(4)}\rangle\,2^{k/2-|\nu|}.
\]
The Gram matrices differ by invertible diagonal factors. The first assertion proves the second one.
\end{proof}

Consider a quantum rotation fixing a real $r$-plane pointwise. After changing basis we have a block matrix with an identity block and a free orthogonal block. This provides examples for every possible value of $f$.

\begin{thm}\label{axis}
For $0\leq r\leq N-2$ take $G$ with fundamental representation
\[
 u=diag(I_r,v),\qquad v\text{ fundamental for }O_{N-r}^+ .
\]
Then $f(G)=r+1$. In particular $f(O_N^+)=1$ and $f(B_N^+)=2$ for $N\geq3$.
\end{thm}
\begin{proof}
Separate the positions occupied by the first $r$ basis vectors, specifying their labels. We obtain orthogonal pieces, on each of which the fixed space is given by the noncrossing pairings of the remaining positions. Thus in degree $k$ we have
\[
 \dim Fix_G(k)=\sum_{2j\leq k}\binom{k}{2j}r^{k-2j}\frac1{j+1}\binom{2j}{j}.
\]
These are the moments of $r+y_1$ by the semicircle formula. The even roots tend to $r+2$, giving $f(G)\geq r+1$ by Theorem~\ref{growth}. On the other hand projecting onto the first $r$ directions and $2$ more keeps all the pieces separate and is injective on each by Lemma~\ref{independence}. Thus $f(G)\leq r+1$.

For $B_N^+$ the bistochastic relations say that $u$ fixes the constant unit vector. In an orthonormal basis starting with this vector the only remaining condition is orthogonality of the complementary block. This is the case $r=1$.
\end{proof}

The preceding proof uses the dimensions before projection. At the critical frame size we can also compute the rank after projection.

\begin{prop}\label{axisrank}
Let $G$ be as in Theorem~\ref{axis}, and suppose the $(r+1)$-frame $P$ is injective on the fixed $r$-plane. Then for $k\geq1$ we have
\[
 rank\big(P^{\otimes k}|_{Fix_G(k)}\big)
   =\frac{(r+1)^k+(r-1)^k}{2}.
\]
In particular for $B_N^+$ with $N\geq3$ the rank on a generic $2$-frame is $2^{k-1}$, and the first dependence occurs in degree $4$.
\end{prop}
\begin{proof}
Let $U$ be the image of the fixed plane, and let $\zeta$ be a real unit vector perpendicular to $U$ in the target. On a paired set of legs the complementary cup has image
\[
 T_{r+1}-\sum_{i=1}^r Pe_i\otimes Pe_i
       \ \in\ \zeta\otimes \zeta+U^{\otimes2},
\]
where $T_{r+1}$ is the cup in the target. We can subtract the part in $U^{\otimes2}$ by using fixed letters at the $2$ positions. Thus we get precisely the words with an even number of $\zeta$'s and arbitrary basis vectors of $U$ elsewhere. Indeed we can pair successive occurrences of $\zeta$ without crossings. Counting these words gives the formula. When $r=1$ the first $4$ dimensions before projection are $1,2,4,9$, giving the last assertion.
\end{proof}

For $B_N^+$ the dimension first exceeds $2^k$ at $k=8$. A relation at a given frame, a relation valid on every frame and a single cumulant giving the exact group are $3$ different requirements.

The half-commutation partition $abcabc$ reverses $3$ strings when bent into an operator. Adding it to the category of $O_N^+$ gives the pairings joining odd to even positions, the category of $O_N^*$ \cite{bcs,easy}.

\begin{thm}\label{half}
If the easy category of $G\subset O_N^+$ contains $abcabc$, then $f(G)=N-1$. In particular this holds for $O_N^*$, $B_N^{\#*}$ and the whole series $H_N^{(a)}$ for $a=2,3,\ldots,\infty$.
\end{thm}
\begin{proof}
The reversal of $3$ consecutive positions exchanges the first and third, so we can permute the odd and even positions separately. Starting with adjacent pairs, we obtain the pairings $\pi_\sigma$ joining $2i-1$ to $2\sigma(i)$ for $\sigma\in S_N$. The invariant vector
\[
 w=\sum_{\sigma\in S_N}sgn(\sigma)\xi_{\pi_\sigma}^{(N)}
\]
has coefficient at $(i_1,j_1,\ldots,i_N,j_N)$ given by $\det(\delta_{i_a j_b})$. This is $\varepsilon_{i_1\ldots i_N}\varepsilon_{j_1\ldots j_N}$. Thus $w$ is nonzero and is killed by every proper frame. Apply Theorem~\ref{realize}.
\end{proof}

Together with the classical cases, this deals with all the crossing categories outside the hyperoctahedral part of the classification. Inside that part the half-commutation series has the $4$-block and the congruence, on each block, of the numbers of odd and even positions modulo $a$, with equality at infinity.

We return to the noncrossing categories of \cite{bs} and their variants. For the hyperoctahedral group of \cite{bbc} we will project away the constant direction.

\begin{thm}\label{freecases}
For the $7$ free easy orthogonal quantum groups in dimension $N\geq2$ we have
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{|c|c|}\hline
 \rowcolor{heading}\color{ink}\boldsymbol G&\color{ink}\boldsymbol{f(G)}\\ \hline
 O_N^+&1\\
 B_N^+,\ B_N^{\prime+},\ B_N^{\#+},\ H_N^+&\min(2,N-1)\\
 S_N^+,\ S_N^{\prime+}&\min(3,N-1)\\ \hline
\end{array}
\]
where the full family is required to be nonfree in each case.
\end{thm}
\begin{proof}
The case $N=2$ follows from the result for lines. For $N\geq3$ Theorem~\ref{axis} gives the answers for $O_N^+$ and $B_N^+$. By Theorem~\ref{realize}, injectivity of one $s$-frame on the fixed tensors in every degree gives $f(G)<s$. The same frame works for smaller fixed spaces.

For the $2$ permutation groups with $N\geq4$ all noncrossing partitions occur in degree $2m$. Their vectors remain independent under projection onto the first $4$ coordinates by Lemma~\ref{independence}, since
\[
 P^{\otimes k}\xi_\pi^{(N)}=\xi_\pi^{(4)}
\]
for every $k$. Thus $f(G)\leq3$. Conversely, the dimensions in degree $2m$ are the Catalan numbers
\[
 C_{2m},\qquad C_l=\frac{1}{l+1}\binom{2l}{l}.
\]
Their $2m$-th roots tend to $4$, giving $f(G)\geq3$ by Theorem~\ref{growth}.

For $N=3$ both groups are classical. Indeed for any magic matrix $u$ of size $3$ we have $u_{22}-u_{33}=u_{31}-u_{12}$. Multiplying on either side by $u_{11}$ kills the difference. By permuting the indices we obtain
\[
 u_{11}u_{22}=u_{11}u_{33}=u_{22}u_{33}=u_{22}u_{11}.
\]
This gives commutation for any $2$ entries, and adjoining an independent commuting sign preserves it. Thus we can take all the proper frames.

For $B_N^{\prime+}$ and $B_N^{\#+}$ the fixed spaces are contained in those of $B_N^+$, giving the upper bound $2$. For the lower bound we use just the noncrossing rows of even length with singletons and pairs joining positions of opposite parity.

Put $\eta=N^{-1/2}(1,\ldots,1)^t$. In a putative dependence choose a row with the fewest singletons among those with nonzero coefficient. Project its singleton legs onto $\mathbb C\eta$ and all other legs onto $\eta^\perp$. By minimality, every surviving row has the same singleton positions. On $\eta^\perp$ we are left with noncrossing pairings, independent by Lemma~\ref{independence} since $N-1\geq2$.

In degree $2m$ arrange $j$ double singletons and $2m-2j$ individual points in any order. A noncrossing pairing of the latter respects parity since we insert singletons in pairs. Reading each run of singletons in pairs recovers the arrangement. Thus for either group we have
\begin{eqnarray*}
 \dim Fix_G(2m)&\geq&\sum_{j=0}^m\binom{2m-j}{j}C_{m-j}\\
 &\geq&\frac{1}{(m+1)(2m+1)}\sum_{j=0}^m\binom mj4^{m-j}\\
 &=&\frac{5^m}{(m+1)(2m+1)}.
\end{eqnarray*}
Here we used the largest term in the binomial expansion of $4^l$ to bound $C_l$ from below. Since $\sqrt5>2$, this proves the required lower bound by Theorem~\ref{growth}.

For $H_N^+$ with $N\geq4$ project onto the first $4$ coordinates and then onto the complement of the constant vector. With $\eta_4=(1,1,1,1)^t/2$ and $Q=1-\eta_4\eta_4^t$ we have
\[
 Q^{\otimes k}\xi_\pi^{(4)}=\xi_\pi^{(4)}
   +\sum_{\nu\text{ with a singleton}}c_{\pi\nu}\xi_\nu^{(4)}
\]
for every noncrossing partition $\pi$ with even blocks. Indeed every nonidentity term splits off at least one singleton and preserves noncrossing. Since $\pi$ has no singleton, Lemma~\ref{independence} gives injectivity. This $3$-frame gives $f(H_N^+)\leq2$, which is automatic for $N=3$.

For the converse we give an argument valid down to $N=3$, where independence of the full noncrossing list is no longer available. Consider the graph of tensoring irreducibles by the fundamental representation $u$, with edges counted with multiplicity. The graph is undirected by self-duality and Frobenius reciprocity. It is connected since $u$ generates, and infinite since the diagonal quotient is the dual of the free product of $N$ copies of $\mathbb Z_2$.

The $2$-point and $4$-point fixed spaces have dimensions $1,3$ respectively, by the pair and the $3$ independent partitions with even blocks on $4$ points. Thus $u$ is irreducible and $u^{\otimes2}$ is a sum of $3$ distinct irreducibles. More precisely
\[
 u^{\otimes2}=1\oplus a\oplus b,\qquad
 \dim a=N-1,\qquad \dim b=N^2-N .
\]
Indeed the $4$-block gives the projection onto the diagonal, which contains the invariant line. Its remaining part and the off-diagonal part give $a,b$. Each of $a,b$ has a neighbor other than $u$, since tensoring it with $u$ gives dimension strictly larger than $N$ and contains $u$ just once.

Take an infinite simple path starting at $1$. After $u$ it passes through one of $a,b$. From the other one take one further edge away from $u$. This gives, in the tree of paths without immediate backtracking starting at $1$, a star with center $u$ and arms of lengths $1,2,6$, truncating the infinite path. Passing to this tree avoids any issue of the arms meeting again. Walks from the root project injectively to walks in the graph since each step, with its edge specified, lifts uniquely.

Here is the part of this tree that we use, with the branch continuing to infinity drawn to the right.
\[
\begin{tikzpicture}[x=9mm,y=6mm,thick,baseline=-.6ex]
 \draw[ink] (-1,0) -- (0,0);
 \draw[blue] (0,0) -- (6,0);
 \draw[brown] (0,0) -- (0,-2);
 \fill[ink] (-1,0) circle(1.95pt);
 \foreach \i in {1,...,6} \fill[blue] (\i,0) circle(1.95pt);
 \fill[ink] (0,0) circle(2.35pt);
 \foreach \j in {-1,-2} \fill[brown] (0,\j) circle(1.95pt);
 \node[above,ink] at (-1,0) {$1$};
 \node[above,ink] at (0,0) {$u$};
 \node[above,blue] at (1,0) {$a$};
 \node[left,brown] at (0,-1) {$b$};
 \draw[densely dashed,blue] (6,0) -- (6.85,0);
\end{tikzpicture}
\]
We have exchanged the names of $a,b$ in the picture if needed. The adjacency matrix $A$ of the finite star has norm larger than $2$. Indeed take $v$ equal to $1$ at the center and decreasing linearly to zero one step beyond each arm. We have $(Av)_i=2v_i$ off the center, while at the center we have
\[
 (Av)_u=\frac12+\frac23+\frac67>2 .
\]
This gives the assertion by the Rayleigh quotient. Now $\dim Fix_G(2m)$ counts closed walks of length $2m$ based at $1$, hence dominates $(A^{2m})_{11}$. The latter has $2m$-th root tending to $\|A\|$, by the strictly positive top eigenvector. Thus Theorem~\ref{growth} gives $f(H_N^+)\geq2$, finishing the proof.
\end{proof}

\section{Return words and group-theoretical categories}

For the hyperoctahedral categories the $4$-block is present and the double singleton is absent. Beyond the noncrossing case there are $2$ lists, which we discuss separately. We start with the group-theoretical categories of Raum and Weber \cite{rw}. Here there is a reduction to a group dual, with equality of the frame sizes even though the fixed spaces can be very different.

Use the free product $W$ of countably many copies of $\mathbb Z_2$, with one involution per letter. Let $D$ be a normal subgroup invariant under all relabelings, including identifications of letters, and properly contained in the even length subgroup. In the category $P_D$ a partition belongs to the list when its word of block names belongs to $D$. This is the formulation of \cite{easy}. Write $G_D$ for the associated easy quantum group at size $N$ and $\Gamma_N$ for the subgroup of $W/D$ generated by the first $N$ letters $g_1,\ldots,g_N$. Put
\[
 L_k=\{(i_1,\ldots,i_k)\mid g_{i_1}\ldots g_{i_k}=1\},
 \qquad V_k=span\{e_{i_1}\otimes\ldots\otimes e_{i_k}\mid i\in L_k\}.
\]
Thus $V_k=Fix_{\widehat{\Gamma_N}}(k)$ for the diagonal representation.

\begin{thm}\label{loops}
For the group-theoretical categories $P_D$ we have
\[
 Fix_{G_D}(k)=V_k^{S_N},\qquad f(G_D)=f(\widehat{\Gamma_N}),
\]
where $S_N$ permutes the alphabet. With $\lambda$ the regular representation, put $\rho_N=\|\sum_i \lambda(g_i)\|$. Then
\[
 \limsup_{k\to\infty}(\dim Fix_{G_D}(k))^{1/k}
       =\rho_N\geq2\sqrt{N-1}.
\]
In particular $f(G_D)\geq\lceil\rho_N\rceil-1$, with $f(G_D)=N-1$ whenever $\Gamma_N$ is amenable.
\end{thm}
\begin{proof}
Every summand in a partition vector for $P_D$ is a return word, by stability under identifications. Conversely, an orbit in $L_k$ is specified by the exact equality partition of its indices. This partition belongs to $P_D$, as does each coarsening. Starting with the coarsest ones and subtracting the strict coarsenings, we obtain the orbit sums as linear combinations of partition vectors. This proves the fixed space formula even when $k>N$.

One inequality for the frame sizes follows by inclusion. If $0\ne w\in V_k$ vanishes on all $s$-frames, take
\[
 v=\sum_{\sigma\in S_N}\sigma^{\otimes k}w\otimes\sigma^{\otimes k}\bar w .
\]
This is in $V_{2k}^{S_N}$ and is nonzero, since contracting matching coordinates of the $2$ halves gives $N!\|w\|^2$. Every $s$-frame kills each summand, since $P\sigma$ is again a frame. Thus $f(G_D)\geq f(\widehat{\Gamma_N})$ by Theorem~\ref{realize}.

The orbit count gives $|L_k|/N!\leq\dim Fix_{G_D}(k)\leq |L_k|$. Taking even roots gives the norm $\rho_N$, since $|L_k|$ is the $k$-th moment of the sum of the generators for the group trace. For an amenable group normalized indicators of F{\o}lner sets give $\rho_N=N$.

Every return in the free product of $N$ involutions is a return in $\Gamma_N$. The corresponding adjacency operator on the $N$-regular tree has norm $2\sqrt{N-1}$. Indeed orient the tree towards a fixed end, so each vertex has one parent and $N-1$ children. The operator taking a function to its value at the parent has norm $\sqrt{N-1}$, and the adjacency is the sum of this operator and its adjoint. For the reverse inequality take a rooted subtree with $N-1$ children at each vertex down to depth $R$. On each level $j$ use the value $(N-1)^{-j/2}$, extending by zero elsewhere. The quotient for adjacency is $2R\sqrt{N-1}/(R+1)$. Now apply Theorem~\ref{growth}.
\end{proof}

For $D=1$ the growth is exactly $2\sqrt{N-1}$. In dimension $5$ this is $4$, so the strict inequality in the growth test stops just short of the hyperplanes. In higher dimensions the difference between $N-1$ and the growth tends to infinity. We will get all the hyperplanes anyway.

Here is the algebraic point. Write a word in the letters $e_i$ as a product in the tensor algebra. We can also read its indices in the free product of $N$ copies of $\mathbb Z_2$, with generators $g_i$. Thus $e_i^2$ is a tensor of degree $2$, whereas $g_i^2=1$.

\begin{lem}\label{eliminate}
Let $1\leq s<N$ and let $P:\mathbb C^N\to\mathbb C^s$ be linear. Put
\[
 k_1=2,\qquad k_s=4(2^{s-1}-1)\quad(s\geq2).
\]
There is a nonzero tensor in the kernel of $P^{\otimes k_s}$ supported on return words in the free product, with all walks staying in the ball of radius $s$ about the identity.
\end{lem}
\begin{proof}
Extend $P$ multiplicatively to the tensor algebras. If $Pe_i=0$ take $e_i^{k_s}$. Otherwise choose a relation $\sum_{i=1}^{s+1}c_iPe_i=0$, with $c_1c_2\ne0$ after renumbering. For $s=1$ take $c_1^2e_1^2-c_2^2e_2^2$.

For $s\geq2$ start with $w_i=e_i$. For each $j$ from $s+1$ down to $4$ eliminate letter $j$, replacing the surviving tensors simultaneously by
\[
 w_i'=w_i e_j w_j-w_j e_j w_i\qquad(i<j).
\]
Indeed $\sum_{i<j}c_iPw_i'=0$ since $\sum_{i<j}c_iPw_i=-c_jPw_j$. The common degree goes from $d$ to $2d+1$. Cutting at lengths $d,1,d$ we read $(g_i,g_j,g_j)$ and $(g_j,g_j,g_i)$ respectively, so the supports are disjoint and every word still reads $g_i$.

After $r$ eliminations each walk in $w_i$ stays within distance $r$ of the edge joining its endpoints. Indeed each step of the construction adds a trip out and back along a $j$-edge at one endpoint, with the old walks replacing the steps corresponding to $w_i,w_j$.

After $s-2$ eliminations we have degree $2^{s-1}-1$. Put $a=c_1w_1$, $b=c_2w_2$, $c=c_3w_3$ and take
\[
 F(a,b)=a^2b^2+b^2a^2-ab^2a-ba^2b,\qquad w=F(a,b)-F(a,c).
\]
Expanding gives $F(a,b+ta)=F(a,b)$. Since $Pc=-Pa-Pb$ and $F$ is even in its second variable, $Pw=0$. Reading the $4$ equal parts separately distinguishes all the products, so $w\ne0$. At the level of these parts all walks return within radius $2$, giving radius $2+(s-2)=s$ after substitution.
\end{proof}

For the $5$ vectors $e_1,e_2,e_3,e_4,e_1+e_2+e_3+e_4$ of the introduction put
\[
 w_i=e_ie_5^2-e_5^2e_i\quad(i\leq4),\qquad
 u_i=w_ie_4w_4-w_4e_4w_i\quad(i\leq3).
\]
Thus $F(u_1,u_2)-F(u_1,u_3)$ gives a dependence in degree $28$. It is important here to keep the original letter $e_4$ between the $2$ cubic terms.

For $3$ letters we can compute the rank in every degree. The point is that we can vary the tensor on each pair independently.

\begin{prop}\label{threeletters}
Let $v_1,v_2,v_3$ be $3$ pairwise independent vectors in $V=\mathbb C^2$. The rank of the tensors
\[
 v_{i_1}\otimes\ldots\otimes v_{i_{2m}},\qquad
 g_{i_1}\ldots g_{i_{2m}}=1
\]
for $3$ free involutions is $4^m-\binom{m+1}{2}$. In particular the first dependence is in degree $4$.
\end{prop}
\begin{proof}
A return word is exactly a coloring of a noncrossing pairing, by successively erasing adjacent equal letters. The $3$ squares $v_i^{\otimes2}$ span $Sym^2 V$, as we see by taking $e_1,e_2,e_1+e_2$ up to rescaling and a change of basis. Thus the span $U_m$ in question is the sum over the noncrossing pairings of the spaces obtained by placing an arbitrary symmetric tensor on each pair.

We claim that the annihilator of $U_m$ consists of the forms symmetric separately in the odd and even positions and skew under interchange of these $2$ lists. Such forms do vanish, since exchanging the ends of every pair interchanges the lists up to permutations. Their dimension is $\binom{m+1}{2}$, since $\dim Sym^m V=m+1$.

The claim is clear for $m=1$. At $m=2$ we have $2$ spaces of dimension $9$, meeting in $Sym^4 V$ since the transpositions along the $2$ pairings generate $S_4$. This gives rank $9+9-5=13$, as required.

For $m\geq3$ let $F$ annihilate $U_m$. Contracting $F$ against any symmetric tensor on neighboring legs gives a form annihilating $U_{m-1}$, by inserting a pair. For $1\leq j\leq 2m-2$ consider
\[
 F-(j\ j+2)F .
\]
Contract this difference on any neighboring legs in the cyclic complement of $j,j+1,j+2$. We get zero by induction, since the $2$ transposed positions still have the same parity. The difference is therefore alternating on the remaining $2m-3$ consecutive legs, hence zero since $\dim V=2$. This gives the separate symmetries.

Finally, symmetrizing the tensors for the pairing of consecutive points separately on the odd and even positions sends
\[
 u_1^{\otimes2}\otimes\ldots\otimes u_m^{\otimes2}
 \ \to\ (u_1\ldots u_m)^{\otimes2},\qquad u_i\in V,
\]
where the product on the right is in $Sym^m V$. Every binary form over $\mathbb C$ factors into linear forms. Thus $F$ vanishes on all squares in $Sym^m V\otimes Sym^m V$, giving the required skew symmetry by polarization.
\end{proof}

How early can one get a dependence in higher dimensions? For $N$ vectors in general position in $\mathbb C^{N-1}$ the answer depends only on $N$. Indeed we can take the coordinate vectors and their sum, by changing basis and rescaling. Write $b_N$ for this first degree. We obtain the following ranks, with the number of returns given after the slash.
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{|c|rrrr|c|}\hline
\rowcolor{heading}
 N& k=4 & k=6 & k=8 & k=10 & b_N \\ \hline
 3&13/15&58/87&246/543&1009/3543&4\\
 4&28/28&232/232&2092/2092&19864/19864&12\\
 5&45/45&485/485&5725/5725&71445/71445&20\leq b_5\leq28\\ \hline
\end{array}
\]
The first row follows from Proposition~\ref{threeletters}. The upper bounds are those of Lemma~\ref{eliminate}. For comparison, the number of returns first exceeds $(N-1)^k$ in degrees $6,26$ for $N=3,4$ respectively, and never does so for $N=5$ by Theorem~\ref{loops} and its proof.

We give the finite verification of the lower bounds, reproduced by \texttt{returns.cpp} in the accompanying code. Independence in even degree $k$ implies independence in smaller even degrees by appending pairs. Rescale our vectors so that $\sum_i v_i=0$. Given a return word $w$, choose a second letter $t_j\ne w_j$ at each position. There is a linear form taking values $1,-1$ at $v_{w_j},v_{t_j}$ and zero elsewhere, since these values respect the unique relation. The product of these forms tests only words with
\[
 i_j\in\{w_j,t_j\}\qquad(1\leq j\leq k).
\]
If $w$ is the only return left among these words, its coefficient in any dependence is zero. We can erase its whole orbit under rotation, reversal and permutation of letters by applying the same test with the positions and letters permuted.

To check a proposed test, pair the first position with each possible partner, using each letter common to the $2$ sets. Repeat on the inside and the outside. This lists all compatible returns by the noncrossing pairing description. The particular choices of $t_j$ affect only the search for a test. Here are the counts for the successful eliminations.
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{|cc|r|r|r|}\hline
\rowcolor{heading}
 N& k&\text{Returns}&\text{Orbits}&\text{Orbits left after successive passes}\\ \hline
 4&10&19\,864&73&49,\ 29,\ 20,\ 12,\ 7,\ 0\\
 5&18&2\,321\,105\,525&564\,258&349812,\ 204876,\ 104737,\ 38055,\ 4970,\ 36,\ 0\\ \hline
\end{array}
\]
Thus $b_4=12$, and the $5$-vector problem is reduced to the even degrees from $20$ to $28$. For the frame size itself the existence of the relation suffices.

\begin{thm}\label{allreturns}
For every discrete group $\Gamma$ with a list of $N\geq2$ involutive generators, and for every group-theoretical category $P_D$, we have
\[
 f(\widehat\Gamma)=f(G_D)=N-1
\]
using the diagonal representation for the group dual.
\end{thm}
\begin{proof}
Every return in the free product is a return in $\Gamma$. Thus Lemma~\ref{eliminate} gives a kernel on the fixed space for every hyperplane, in the same degree for all hyperplanes. Apply Theorem~\ref{growth}, then Theorem~\ref{loops}.
\end{proof}

In particular this covers $H_N^{[a]}$, where $D$ is normally generated by $(bc)^a$ on pairs of letters, with no added relations for $a=\infty$. The series $H_N^{(a)}$ has the same answer by Theorem~\ref{half}, for a different reason.

How many cumulants do we need for a group-theoretical category? There is a distinction here between a finite presentation in dimension $N$ and a finite list of partitions working in all dimensions.

\begin{thm}\label{presentation}
The quantum group $G_D$ is defined by finitely many tensors if and only if $\Gamma_N$ is finitely presented. Thus a single higher cumulant suffices at every attainable frame size precisely in this case.
\end{thm}
\begin{proof}
Given a finite defining list, impose on $N$ involutions the relations that all words in its supports read $1$. The resulting group maps onto $\Gamma_N$. Its diagonal dual fixes the list, hence fixes all orbit sums in Theorem~\ref{loops}. Each word in such a sum must therefore read $1$, proving injectivity.

Conversely, take a finite presentation on our involutions, by adjoining these generators and eliminating the old ones if necessary. Impose the orbit sums of the relators, the $4$-block and the intertwiner
\[
 T(e_i\otimes e_j\otimes e_k)=\delta_{ij}e_k\otimes e_i\otimes e_i .
\]
The latter bends to $baabaa$, a return word. The $4$-block gives $\sum_j u_{ij}^4=1$. Since $\sum_j u_{ij}^2=1$ and each $u_{ij}^2-u_{ij}^4\geq0$, the squares $p_{ij}=u_{ij}^2$ are projections, forming a magic matrix. Comparing the coefficient at $(l,a,a)$ on input $(i,i,k)$ in the intertwiner equation gives
\[
 p_{ai}u_{lk}=u_{lk}p_{ai}.
\]
Thus the products $\prod_j p_{\sigma(j)j}$ for $\sigma\in S_N$ are central projections summing to $1$. On each nonzero summand we have $u_{ij}=\delta_{i\sigma(j)}v_j$ for involutions $v_j$. Since $\sigma$ permutes each orbit bijectively, fixing the relator sums imposes every relator on the $v_j$. All return words now read $1$ on this summand, so all orbit sums are fixed. Apply Theorem~\ref{single}.
\end{proof}

Here is an easy example requiring infinitely many cumulants. Let $W_0$ be the even subgroup of $W$ and put $D=W_0''$, the second derived subgroup. Relabelings preserve $D$. For $N\geq3$ we have
\[
 \Gamma_N=(F/F'')\rtimes\langle g_1\rangle,\qquad
 F=\langle g_1g_2,\ldots,g_1g_N\rangle
\]
where $F$ before taking the quotient is free. Indeed adjoining an involution inverting each free generator recovers the free product of involutions by changing generators. Identifying all later letters with $g_1$ gives a retraction, so there are no extra relations.

To see that $\Gamma_N$ is not finitely presented, use the modified lamp groups of Proposition~\ref{lamps}. Send $x=g_1g_2$ to $t$, $y=g_1g_3$ to $a_0$, the remaining free generators to $1$ and $g_1$ to $b$. This respects the inversion action. Each word in $F'$ uses only lamps, since its translation exponent is zero. Thus any finite list in $F''$ vanishes for large $L$, by writing its members as products of commutators of words in $F'$ and making all lamps involved commute. But $[x,y]=xyx^{-1}y^{-1}$ and its conjugate by $x^q$ have images
\[
 a_1a_0,\qquad a_{q+1}a_q .
\]
For $q>L+1$ they do not commute, as we see by killing all lamps except those at $0,q$. Hence no finite list suffices.

\section{The higher hyperoctahedral series}

There is one more series in the classification of Raum and Weber \cite{rw}. Its generators are obtained by going out along a path, retracing it and doing this twice, with the same block names on both trips. We will use walks on finite trees to produce independent fixed vectors.

Write $G_N^{(h)}$ for the easy quantum group with category generated by
\[
 \pi_l=(a_1\ldots a_l a_l\ldots a_1)^2,\qquad 1\leq l\leq h,
\]
with distinct letters, where $h=1,2,\ldots,\infty$. Thus $G_N^{(1)}=H_N^+$. The fixed spaces increase with $h$, so $f(G_N^{(h)})$ cannot decrease.

Let us recall the membership test from the orthogonal classification in \cite{easy}. Name the blocks of a partition by distinct letters and read in the free product $W$ of the corresponding copies of $\mathbb Z_2$. We use cyclic order and write $|g|$ for reduced length. The conditions are as follows.
\begin{enumerate}
\item The whole row reads $1$.
\item Each open gap between successive occurrences of the same letter reads $1$.
\item For crossing blocks $a,b$ each open arc from a visit to $a$ to a visit to $b$ reads a word in
\[
 \bigcup_{|g|\leq h-2}\langle a\rangle g\langle b\rangle .
\]
This excludes crossings at $h=1$ and imposes no restriction at $h=\infty$.
\end{enumerate}
Here crossing means interlacing in the circular order. By the gap condition we can use any visits for the last test. Changing the visits can only multiply the reading on the left by a power of $a$ and on the right by a power of $b$.

\begin{thm}\label{treebound}
For any finite tree $T$ of maximum degree at most $N$ and diameter at most $h$, with adjacency matrix $A$, we have
\[
 \limsup_{k\to\infty}(\dim Fix_{G_N^{(h)}}(k))^{1/k}\geq\|A\|.
\]
In particular $f(G_N^{(h)})\geq s$ for every integer $1\leq s<\|A\|$.
\end{thm}
\begin{proof}
Fix a root $o$ and take a closed walk of length $k$ from $o$. Partition its steps according to the unoriented edges used. More generally, group the traversed edges into disjoint sets, each forming a connected subtree, and use one block per set. We claim that all these partitions pass the test.

Indeed each closed walk reads $1$, by erasing immediate returns. Between consecutive visits to a given subtree we start and end at vertices of the subtree without using any of its edges. The vertices must coincide, since the unique path between them lies in the subtree. This gives the gap condition.

For crossing blocks $a,b$ choose visits with no intervening occurrence of either block. Between these steps erase the immediate returns. We are left with a simple path which can be extended by the $2$ chosen edges, one at each end, since neither was used in between. The extended path has length at most $h$. Thus the open arc reads a word of reduced length at most $h-2$, as claimed.

Return to the partition $\pi$ with one block per traversed edge. In $\xi_\pi^{(N)}$ keep just those colorings by $1,\ldots,N$ for which incident edges have distinct colors. The resulting tensor is fixed. Indeed inclusion and exclusion over pairs of incident edges gives this restriction, and each set of imposed equalities merges connected sets of edges, as above. The tensor is nonzero since we can color the tree starting from the root, using distinct colors on the outgoing edges and avoiding the incoming color.

These tensors have disjoint supports for distinct $\pi$. To see this, read a color word on the Cayley tree of the free product of $N$ copies of $\mathbb Z_2$, starting at the identity. The coloring defines a map to this tree by reading the path from $o$ to each vertex. The map is injective since each simple path reads a reduced word. Thus the repetitions of unoriented edges in the Cayley tree recover $\pi$ from the color word.

If $T$ has $b$ edges, a partition arises from at most $b!$ walks. Indeed we need only assign distinct edges to its blocks and start at $o$. We obtain
\[
 \dim Fix_{G_N^{(h)}}(2m)\geq\frac{(A^{2m})_{oo}}{b!}.
\]
The strictly positive top eigenvector gives the claimed bound on taking roots. The assertion about frames follows from Theorem~\ref{growth}.
\end{proof}

For an example of the construction take the following tree, rooted at $o$. We label edges by their block names.
\[
\begin{tikzpicture}[x=11mm,y=6mm,baseline=-.6ex,thick]
\draw[ink] (0,0) -- node[above] {$a$} (1,0);
 \draw[blue] (1,0) -- node[above left] {$b$} (2,1);
 \draw[black] (1,0) -- node[below left] {$c$} (2,-1);
 \draw[brown] (2,-1) -- node[below] {$e$} (3,-1);
 \foreach \i/\j in {0/0,1/0,2/1,2/-1,3/-1} \fill[ink] (\i,\j) circle(1.85pt);
 \node[left,ink] at (0,0) {$o$};
 \node[right] at (4,0) {$ {\color{ink}a}\,{\color{blue}b\,b}\,{\color{black}c}\,{\color{brown}e\,e}\,{\color{black}c}\,{\color{blue}b\,b}\,{\color{ink}a}$};
\end{tikzpicture}
\]
For the walk on the right, the colors at $a,b,c$ must all differ. The color at $e$ must differ from the one at $c$, but it may agree with either of the first $2$ colors. Even then we can recover the repeated edges by reading the walk on the Cayley tree.

Taking the star with $N$ edges gives every $s<\sqrt N$ already at $h=2$. To go further let us use several generations of vertices.

\begin{cor}\label{treegrowth}
For $N\geq2$ we have
\[
 \lim_{h\to\infty}\limsup_{k\to\infty}(\dim Fix_{G_N^{(h)}}(k))^{1/k}
 =\limsup_{k\to\infty}(\dim Fix_{G_N^{(\infty)}}(k))^{1/k}
 =2\sqrt{N-1}.
\]
In particular each integer $1\leq s<2\sqrt{N-1}$ is attained at a finite level.
\end{cor}
\begin{proof}
Use a rooted tree with $N-1$ children per vertex down to depth $R$, of diameter at most $2R$. On the normalized indicators of the levels the adjacency matrix is the path matrix on $R+1$ vertices with off-diagonal entries $\sqrt{N-1}$. The sine vector gives
\[
 f(G_N^{(h)})\geq s\qquad\text{if}\qquad
 h\geq 2R,\qquad 1\leq s<2\sqrt{N-1}\cos\frac{\pi}{R+2}.
\]
The same eigenvalue bounds the growth from below. For the upper bound, the full word condition puts every fixed tensor on the closed words in the free product. Their growth is $2\sqrt{N-1}$, as in the proof of Theorem~\ref{loops}.
\end{proof}

We can improve the tree estimate without increasing $h$. The point is that we need not give the same block name to all trips along a terminal edge. This makes a difference when the norm of the tree is an integer.

\begin{thm}\label{extension}
Let $T$ be a finite tree of diameter at most $h$ and maximum degree at most $N$. Choose a root of degree at least $2$ and let $R$ be its maximum distance to a vertex. Form $T'$ by attaching one new edge to each leaf at distance $R$, and let $A'$ be its adjacency matrix. Then
\[
 f(G_N^{(h)})\geq s
\]
for every integer $1\leq s<\|A'\|$.
\end{thm}
\begin{proof}
A closed walk from the root of $T'$ is a closed walk in $T$ with some extra trips of length $2$. Keep the partition of the old steps by edges, and use a separate pair for each extra trip, even when several trips use the same new edge. Impose different colors on incident old edges as before. On each extra pair require only that its color differ from the color of the old edge leading to that leaf.

These tensors are fixed. To see this use inclusion and exclusion, first on the old edges and then on the extra pairs. After the old identifications we have a partition in the category by the proof of Theorem~\ref{treebound}. At a visit to a leaf, let $a$ be the name of the arriving block. Each extra pair to be identified with $a$ can be inserted by replacing the occurrence of $a$ by $aaa$. This operation is available by bending the $4$-block $\pi_1$ into one input and $3$ outputs. Insert all these copies first, and then insert the remaining pairs at their prescribed positions. This gives every term of the expansion.

Every tensor is nonzero. We claim that its support determines the partition, including the positions of the extra trips. Read a color word in the Cayley tree starting at the identity. The old part embeds as before. At the image of an old leaf the extra trips go outwards, since their color differs from the incoming one. Thus the distance from the identity records the distance from the root at every step. We recognize the extra trips precisely by the visits to level $R+1$. Erasing them recovers the old color walk, hence the old edge partition. With $b$ old edges we again have at most $b!$ walks per partition, because the new edge at each extended leaf is unique. The bound now follows by counting walks in $T'$ as before.
\end{proof}

For the star this gives $\|A'\|=\sqrt{N+1}$, by restricting to the levels, where the $2$ successive entries are $\sqrt N,1$. In particular $f(G_N^{(2)})\geq[\sqrt N]$ even when $N$ is a square.

We now use the tree in a different way. A return word can use the same color on distant edges. In a partition we have a separate block for each edge, and the fixed tensor sums over the possible colors. To use a linear dependence for one coloring we have to deal with all the others as well.

\begin{lem}\label{tour}
Let $T$ be a finite tree rooted at $o$, of maximum degree at most $N$ and diameter at most $h$. Fix an $s$-frame $P$. Suppose that for each proper edge coloring $c$ by $1,\ldots,N$ the vectors
\[
 Pe_{c(b_1)}\otimes\ldots\otimes Pe_{c(b_k)}
\]
indexed by the closed walks $b_1,\ldots,b_k$ from $o$ are linearly dependent. Then a tensor power of $P$ fails to be injective on the fixed space of $G_N^{(h)}$, in a degree depending only on $T,N,k$.
\end{lem}
\begin{proof}
List the walks as $w_1,\ldots,w_r$ and write $v_i(c)$ for the color tensor of $w_i$ before applying $P$. For a given coloring these are distinct basis vectors, since the current vertex and the next color determine the next edge. Put
\[
 A_c=\sum_{\sigma\in S_r}sgn(\sigma)
     v_{\sigma(1)}(c)\otimes\ldots\otimes v_{\sigma(r)}(c),
 \qquad v=\sum_c A_c\otimes A_c .
\]
Each $A_c$ is real and nonzero. Thus $v\ne0$, by contracting matching coordinates of its $2$ halves. The hypothesis gives $P^{\otimes kr}A_c=0$ for every $c$.

In the expansion of $v$ each pair of permutations gives a concatenation of closed walks, summed over all proper colorings. On the subtree visited, this is the fixed tensor of Theorem~\ref{treebound} times the number of extensions of a coloring to $T$. This number is constant, since we can add the other edges one by one, with $N-d$ choices when $d$ colors are already used at the attaching vertex. Thus $v$ is fixed, giving the assertion in degree $2kr$.
\end{proof}

For short walks we can improve the count by taking account of the symmetries of their projected tensors.

\begin{thm}\label{shortwalks}
Let $1\leq s<N$. We have $f(G_N^{(h)})\geq s$ under either of the following conditions.
\[
 \begin{array}{ll}
 h\geq2,&\displaystyle N>\frac{s(s+1)}2,\\[4pt]
 h\geq4,&\displaystyle N(N-1)>\frac{s^2(s^2-1)}6.
 \end{array}
\]
The walks needed in Lemma~\ref{tour} have lengths $2$ and $4$, respectively.
\end{thm}
\begin{proof}
Write $v_i=Pe_i$, $E=\mathbb C^s$ and $m=\dim S^2E=s(s+1)/2$, using symmetric powers. On the star with $N$ edges the projected returns of length $2$ are the $N$ vectors $v_i^{\otimes 2}$ in $S^2E$. This proves the first assertion by Lemma~\ref{tour} and Theorem~\ref{growth}.

Now use the ball of radius $2$ in the $N$-regular tree. Whatever the proper coloring, we have the following combinations of returns, which are independent before projection.
\[
 iijj+jjii-ijji-jiij\qquad (i<j).
\]
Indeed at each neighbor of the root we have all $N$ colors, and different unordered pairs give disjoint supports. After projection each combination belongs to
\[
 (1-\rho)S^2(S^2E),
\]
where $\rho$ cyclically permutes the $4$ tensor factors. This follows by applying $1-\rho$ to the sum of the first $2$ projected words. Rotation fixes $S^4E\subset S^2(S^2E)$ pointwise. Thus the dimension of this image is at most
\[
 \binom{m+1}{2}-\binom{s+3}{4}=\frac{s^2(s^2-1)}{12}.
\]
Our hypothesis gives a dependence among the $\binom N2$ projected combinations. Applying Lemma~\ref{tour} and Theorem~\ref{growth} again proves the result.
\end{proof}

For instance we obtain $3$-frames at level $2$ for $N\geq7$, and already for $N\geq5$ at level $4$.

For a single tree of diameter at most $3$ the first numerical condition is optimal. Indeed if $N\leq s(s+1)/2$, choose an $s$-frame for which the $v_i^{\otimes 2}$ are independent. We can start with the coordinate vectors and enough sums of $2$ distinct coordinate vectors, then orthonormalize the rows. Complete the tree to a double star with central edge of color $c$. By attaching common paths at both ends it suffices to consider walks between centers.

Each such walk is determined by its sequence of crossings of the central edge and trips to a leaf and back. Thus we need independence of products of
\[
 v_c,\qquad v_i^{\otimes2}\quad(i\ne c).
\]
Order a basis of $E$ with $v_c$ first and use lexicographic order on words. By elimination the quadratic span has a basis with distinct leading words, taking the largest word each time. None starts with $v_c$, since the only symmetric tensors in $v_c\otimes E$ are multiples of $v_c^{\otimes2}$. The leading word of a product therefore determines all its factors, by reading one letter when we see $v_c$ and $2$ letters otherwise. This gives independence, which persists on changing back to the original quadratic basis.

We can now pass from the group dual to a finite level of the series. The same ball works for all the colorings and all the frames.

\begin{thm}\label{alltrees}
For $1\leq s<N$ we have
\[
 f(G_N^{(h)})\geq s\qquad\text{whenever}\qquad h\geq2s .
\]
In particular all proper frames are possible for $h\geq2N-2$, including $h=\infty$.
\end{thm}
\begin{proof}
Take the ball of radius $s$ in the $N$-regular tree. Every proper coloring identifies it with the ball of the same radius in the Cayley tree of the free product. Indeed at the root all $N$ colors occur, and at each subsequent interior vertex the outgoing edges use all colors other than the incoming one. Thus each reduced word of length at most $s$ occurs exactly once on a path from the root.

For an arbitrary $s$-frame apply Lemma~\ref{eliminate}. All words in its support are read on closed walks in this ball for every coloring. We can therefore apply Lemma~\ref{tour} with $k=k_s$, since the diameter is $2s$. Theorem~\ref{growth} gives the result.
\end{proof}

In particular $f(G_4^{(h)})=3$ for $h\geq6$ and $f(G_5^{(h)})=4$ for $h\geq8$. The second conclusion is beyond the reach of the strict growth test even at the limit, by Corollary~\ref{treegrowth}. In fact for $N\geq6$ we have
\[
 \limsup_{k\to\infty}(\dim Fix_{G_N^{(\infty)}}(k))^{1/k}
 =2\sqrt{N-1}<N-1=f(G_N^{(\infty)}).
\]
Thus the gap between the frame size and the growth can be arbitrarily large.

We compare the bounds below. Each entry gives in order the bound from counting walks in Theorems~\ref{treebound} and~\ref{extension}, the one from the short walks in Theorem~\ref{shortwalks}, and the one from elimination in Theorem~\ref{alltrees}. In the first entry of each triple we include the initial bound $2$ from $H_N^+$. In the second we start at $1$.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{|c|ccccccc|}\hline
\rowcolor{heading}
 N\backslash h&2&4&6&7&8&10&12\\ \hline
 4&2/2/1&2/2/2&2/2/3&3/2/3&3/2/3&3/2/3&3/2/3\\
 6&2/2/1&3/3/2&3/3/3&3/3/3&3/3/4&4/3/5&4/3/5\\
 10&3/3/1&4/4/2&4/4/3&5/4/3&5/4/4&5/4/5&5/4/6\\
 17&4/5/1&5/6/2&6/6/3&6/6/3&6/6/4&7/6/5&7/6/6\\ \hline
\end{array}
\]
For the count we take the full ball of radius $h/2$ at even levels. At odd levels join $2$ centers by an edge, with $N-1$ children per vertex on each side down to depth $(h-1)/2$. Root at one center. On normalized level indicators the successive weights are $\sqrt N,\sqrt{N-1},\ldots$ for the ball, and $\sqrt{N-1}$ on both sides of the central weight $1$ for the second tree. The extension adds a terminal weight $1$. These matrices give the norms by symmetry of the positive top eigenvector. The algorithm in \texttt{trees.py} compares the norms to integers using the leading principal minors.

In particular for $N=4$ the value is $2$ at level $1$ and $3$ from level $6$ on. The intermediate levels lead to the following problem.

\begin{question}\label{openlevels}
For $N\geq4$ what are the values of $f(G_N^{(h)})$ at $2\leq h<2N-2$? At which level do we first get all hyperplanes? In dimension $4$, can one combine walks on different trees to get $3$-frames at any of the levels $2,3,4,5$?
\end{question}

There is a limitation to the use of a single tree here. In dimension $4$ the radius $3$ in our construction cannot be replaced by a tree of diameter $5$, even if we allow arbitrarily long walks. The same obstruction works in higher dimensions.

\begin{prop}\label{shorttree}
Let $N\geq4$ and let $P$ be an $(N-1)$-frame for which any $N-1$ columns are independent. On any properly colored tree of degree at most $N$ and diameter at most $5$, the projected color tensors of walks of given length between $2$ given vertices are linearly independent.
\end{prop}
\begin{proof}
We can complete the tree to one with $2$ adjacent centers, each having $N-1$ other neighbors, called children, and each child having $N-1$ leaves. Indeed take the middle edge of a longest path, or a middle vertex and an adjacent edge for even diameter, and fill in missing branches using the unused colors. We can fix the terminal vertex to be one of the centers by appending a common path. Rescale the columns $v_i$ of $P$ so that $\sum_i v_i=0$. This only rescales individual tensors.

Write $R_y(k)$ for the span of the projected words of length $k$ from $y$ to the chosen center. At either center $o$ write $S_i(k)$ for the space from its child on the edge of color $i$. We claim that $S_i(k)\cap S_j(k)=0$ for distinct children of the same center. This holds at lengths $0,1$. For $k\geq2$ we have
\[
 S_i(k)=v_i\otimes R_o(k-1)+
 \sum_{l\ne i}v_l\otimes v_l\otimes S_i(k-2)
\]
since a step to a leaf forces the next step.

For a vector in the intersection write the $2$ expansions as $\sum_l v_l\otimes C_l$ and $\sum_l v_l\otimes D_l$. The differences $C_l-D_l$ are all equal. For each of the at least $2$ indices outside $\{i,j\}$ this difference starts with $v_l$, so it is zero. At these indices we now have $C_l=D_l=0$ by induction.

At $l=i$ we have $C_i=D_i=v_i\otimes z$ with $z\in S_j(k-2)$ and $v_i\otimes z\in R_o(k-1)$. Expand the latter by the first step from $o$. Comparing coefficients as above shows that $z$ belongs to $S_i(k-2)$ plus the common intersection of the spaces from all other neighbors at length $k-2$. This intersection is zero, since there are at least $2$ other children. Thus $z=0$, again by induction. The case $l=j$ is identical.

Finally use induction on the length for independence of the walks. At a center a dependence between the first steps would require a vector common to all the neighboring spaces, which we have excluded. At a child, project the first factor modulo $v_i$ in the displayed formula. The second factors $v_l$ for $l\ne i$ are independent and the first factors survive. This separates all the trips to leaves and leaves only the inward step. At a leaf the first step is forced.
\end{proof}

This excludes one way of lowering the bound. A fixed tensor can still be a linear combination coming from many different trees.

\section{The least order of a single cumulant}

We can ask a related question about the order of the cumulants. How far do we have to go in the moments to distinguish $2$ successive levels? Apart from coincidences in small dimensions the length of the defining row gives the exact answer.

\begin{lem}\label{separateh}
For $N\geq4$ and $h\geq2$, or $N=3$ and $h\geq3$, the fixed spaces of $G_N^{(h-1)}$ and $G_N^{(h)}$ agree in degrees below $4h$ and differ in degree $4h$.
\end{lem}
\begin{proof}
A row passing the test at $h$ but failing at $h-1$ has crossing letters $a,b$ with shortest comparison of length $h-2$, allowing multiplication by the end letters. Erase all other letters. In the cyclic row left over there are at least $4$ runs, each of even length by the open gap test for the other letter. At each change of letter we erased at least $h-2$ positions. This gives at least $4(2+h-2)=4h$ positions in all.

To prove strictness we construct an orthogonal matrix of operators fixing the rows $\pi_l$ for $l<h$ and failing to fix $\pi_h$. We can use the universal relations since these rows generate the category. For tuples $I,J$ of length $l$ put
\[
 Q_J=u_{i_lj_l}\ldots u_{i_1j_1},\qquad B_J=Q_J^*Q_J,
\]
keeping $I$ fixed. We have $\sum_J B_J=1$ by orthogonality. At the output $(I\widehat I)^2$, with $\widehat I$ the reversal, the fixed vector equation for $\pi_l$ reads $\sum_J B_J^2=1$. Since $0\leq B_J\leq1$, this forces all $B_J$ to be projections. Conversely, if they are projections for every $I$, the equations at these $N^l$ outputs exhaust the squared norm $N^l$ of the partition vector. By unitarity all other coefficients vanish.

Use the Cayley tree of the free product of $N$ involutions. Give each edge $e$ projections $p_e^i$ on $\mathbb C^2$ so that at every vertex $x$ the matrix $(p_{e_j(x)}^i)_{ij}$ is magic, where $e_j(x)$ joins $x$ to $xg_j$. Put
\[
 u_{ij}(\delta_x\otimes v)=\delta_{xg_j}\otimes p_{e_j(x)}^i v .
\]
These operators are self-adjoint since the edge is unoriented. Their squares form a magic matrix, so distinct entries in any row or column have orthogonal supports and $u$ is orthogonal. On each initial fiber $Q_J$ follows the path with labels $J$, multiplying the indicated projections. When these commute, $B_J$ on this fiber is a projection.

For $h\geq3$ draw a path of length $h-2$ alternating the labels $1,2$. At either end draw the doubly infinite line using the $2$ labels in $\{1,2,3\}$ other than the incident path label. The lines are at distance $h-2$. For $h=2$ use lines through one vertex with labels $1,2$ and $3,4$. Start with $p_e^i=\delta_{ij}1$ on an edge labeled $j$. Along the first line replace the corresponding $2$ by $2$ identity matrix by
\[
 \begin{pmatrix}p&1-p\\1-p&p\end{pmatrix}
\]
and along the second do the same with $q$, where $p,q$ are rank one projections with $pqp=p/2$. This preserves the magic condition. A walk of length less than $h$ cannot use edges of both lines. But the path from the first line to the second with one extra edge at either end gives, for $I=J$ its labels, the operator $B_J=pqp=p/2$ on the initial fiber. This proves strictness.
\end{proof}

Let us deal with the initial level, where the length of the defining row is too small to give a cumulant vanishing on lines.

\begin{prop}\label{firstorderh}
For $N\geq2$ the least order of a single higher cumulant giving exact symmetry $H_N^+$ and standard semicircles on lines is $8$.
\end{prop}
\begin{proof}
Write $C(\pi)$ for the sum of the rotations of $\xi_\pi^{(N)}$, counting all positions, and $p_j=\sum_i t_i^j$. We use the noncrossing partitions with even blocks. In degree $4$ a tensor vanishing on lines can involve only pairings, by independence of $p_4,p_2^2$. In degree $6$ the rows of type $4+2$ form a single cyclic orbit, since the pair must be adjacent. Thus after cyclic averaging only $C(aaaabb)$ and $\xi_{aaaaaa}^{(N)}$ occur besides pairings. For $N\geq3$ the polynomials $p_2^3,p_4p_2,p_6$ are independent, by evaluating at vectors with $1,2,3$ entries equal to $1$ and the others zero.

For $N=2$ the only relation up to multiples is $2p_6-3p_4p_2+p_2^3=0$. This already holds at the tensor level in the form
\[
 4\xi_{aaaaaa}^{(2)}-C(aaaabb)+\xi_{aabbcc}^{(2)}+\rho\xi_{aabbcc}^{(2)}=0,
\]
where $\rho$ rotates the $6$ positions by one step. Indeed at a constant word the coefficients give $4-6+2=0$. At a word with multiplicities $4,2$ the last $2$ terms together contribute $1$ precisely when the minority letters are cyclic neighbors, as does $C(aaaabb)$. All other words give zero. Thus in every dimension the tensors in question are combinations of pairings, fixed by all of $O_N^+$. Odd degrees are excluded by $-I_N$.

In degree $8$ take
\[
 D=C(aaaabbcc)-C(aabbaacc).
\]
Each sum is unchanged by reversal and gives $8p_4p_2^2$ on the line. Capping positions $5,6$ and $7,8$ gives the following coefficients for the $2$ sums.
\[
 \begin{array}{c|ccc}
 &aaaa&aabb&abba\\ \hline
 C(aaaabbcc)&N^2+2&3N&2\\
 C(aabbaacc)&2&4N&2
 \end{array}
\]
Indeed one identifies the names on each capped pair, gaining a factor $N$ whenever a block disappears. In particular the difference gives $N^2\xi_{aaaa}^{(N)}-N\xi_{aabb}^{(N)}$. Thus fixing $D$ recovers the $4$-block, and conversely $H_N^+$ fixes $D$. Take a small nonzero real multiple of $D^*$ as the only higher cumulant and apply free transport.
\end{proof}

There are $2$ coincidences in small dimensions. For a cubic orthogonal matrix of size $3$ the squares form a magic matrix, hence commute by the argument in Theorem~\ref{freecases}. Thus any product of $2$ entries is a partial isometry, by the criterion for products recalled below. By the test with $B_J$ in Lemma~\ref{separateh} we obtain $G_3^{(2)}=G_3^{(1)}$. In size $2$ the squares are $p,1-p$ for a single projection $p$, so every entry commutes with $p$. All products are then partial isometries, being zero or products of unitaries in one of the $2$ corners. Consequently $G_2^{(h)}=H_2^+$ at every level.

A cumulant must also be cyclic, satisfy the reality condition and vanish on the lines. We can meet all these requirements without increasing the order.

\begin{thm}\label{orderh}
For $N\geq3$ and $2\leq h<\infty$ the least order of a single higher cumulant giving exact symmetry $G_N^{(h)}$ and standard semicircles on lines is
\[
 d_1(G_N^{(h)})=4h .
\]
At $h=1$ the answer is $8$. For $N\geq3$ every family of exact symmetry $G_N^{(\infty)}$ has infinitely many nonzero cumulants.
\end{thm}
\begin{proof}
The case $h=1$ is Proposition~\ref{firstorderh}. For $h\geq2$ the lower bound follows from Lemma~\ref{separateh} except at $N=3,h=2$, where it follows from Proposition~\ref{firstorderh} and $G_3^{(2)}=H_3^+$. At infinity any finite list of fixed vectors is already fixed at a finite level, by expanding in partition vectors. The strict inclusions therefore give the last assertion as well.

Write $\xi_l=\xi_{\pi_l}^{(N)}$ and let $\rho$ rotate the $4h$ positions by one step. For the upper bound take
\[
 D=\sum_{j=0}^{4h-1}\rho^j(\xi_h-\xi_1^{\otimes h}).
\]
This is cyclic and fixed by conjugate reversal. Both terms before rotation give $(\sum_i t_i^4)^h$ on a constant real input $t$. We show that fixing $D$ recovers precisely the defining rows.

Cap the legs after the first $4$ in successive pairs. The result is a combination of $\xi_1$ and the $2$ noncrossing pairings, since capping preserves the category. The cyclic sum of $\xi_1^{\otimes h}$ contributes at least $hN^{h-1}$ to the coefficient of $\xi_1$ before subtraction, from the $h$ rotations starting at a block boundary. In the cyclic sum of $\xi_h$ each cap either repeats a name or identifies neighbors $a_i,a_{i+1}$. All occurrences of this neighboring pair in either order start at the same parity, that of $i$ before rotation. Thus the identifications involve disjoint pairs of names. To give $\xi_1$ the $4$ survivors must therefore use at most $2$ names. For $h\geq3$ this occurs only in the $4$ strings straddling a turn with $2$ positions on either side. For $h=2$ the other strings $aabb,bbaa$ leave the names separate. Each contributing rotation gives at most $N^{h-2}$, since the $2$ surviving names are identified. As $4N^{h-2}<hN^{h-1}$, fixing $D$ forces $\xi_1$ to be fixed.

Thus $u$ is cubic. Indeed $\sum_j u_{ij}^4=\sum_j u_{ij}^2=1$ forces the squares to be projections, which form a magic matrix. We now have invariance of the cyclic sum of $\xi_h$. At the output $(I\widehat I)^2$ with $i_r\ne i_{r+1}$ for $1\leq r<h$, only rotations by multiples of $h$ contribute on either side. Every other rotation has a repeated input at a pair of consecutive distinct outputs, giving zero by cubicity. The surviving rotations give identical rows. Thus $\sum_J B_J^2=1$ in the notation of the lemma.

It follows that products of $h$ entries with successive rows distinct are partial isometries. So are shorter such products, by extending the rows and summing the projections $B_J$ over the extra columns. These projections are mutually orthogonal since they sum to $1$. For arbitrary products of length at most $h$ use induction on length. Equal consecutive rows give zero or a product $Ua^2V$ with $a$ an entry. The shorter products $Ua,aV,UV$ are partial isometries, so $U^*U,a^2,VV^*$ commute pairwise. Here we use the elementary criterion that a product of partial isometries is a partial isometry exactly when the initial projection of the first commutes with the final projection of the second, since a compression of a projection is a projection exactly in the commuting case. Consequently $Ua^2V$ is a partial isometry too.

The test with $B_J$ now gives every $\pi_l$ for $l\leq h$. Conversely these rows give $D$. Taking a small nonzero real multiple of $D^*$ as the only higher cumulant gives the assertion by free transport.
\end{proof}

We can now summarize the computation of $f$. In the table $N\geq2$, and the groups are taken in their fundamental representations.
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{|l|c|}\hline
\rowcolor{heading}
\text{Orthogonal easy quantum groups}& f(G) \\ \hline
\text{Classical groups}&N-1\\
O_N^+&1\\
B_N^+,\ B_N^{\prime+},\ B_N^{\#+},\ H_N^+&\min(2,N-1)\\
S_N^+,\ S_N^{\prime+}&\min(3,N-1)\\
\text{Categories containing }abcabc&N-1\\
\text{Group-theoretical categories }P_D&N-1\\
G_N^{(h)},\ h\geq 2N-2&N-1\\
G_N^{(h)},\ 2\leq h<2N-2,\ N\geq4&\text{Question~\ref{openlevels}}\\ \hline
\end{array}
\]
For $N\leq3$ the initial value for $H_N^+$ already gives every proper frame. Thus the remaining problem for the orthogonal classification is confined to the indicated finite range in each dimension.

\section{Matrix pencils and joint moments}

Let us replace the real coefficients of a linear combination by self-adjoint matrices. For $A_1,\ldots,A_N\in M_n(\mathbb C)$ self-adjoint put
\[
 Y_A(x)=\sum_{j=1}^N A_j\otimes x_j,\qquad
 E_{M_n}=id\otimes E,
\]
where $E_{M_n}$ is the matrix-valued expectation. We continue to write $E$ for the scalar expectation on the tensor product, obtained by composing $E_{M_n}$ with the normalized matrix trace. We write $z_w=z_{i_1}\ldots z_{i_k}$ when $w=i_1\ldots i_k$, and similarly for $x_w$. We can take the scalar law of $Y_A(x)$ with respect to $E$, or we can use $E_{M_n}$ and insert arbitrary matrices between the factors. We will see that the answers to our question are quite different.

For the scalar law, the linearization theorem of Collins and Dykema \cite{cd} and de la Salle \cite{dls} tells us that all the sizes together determine the tracial joint law. How much does a single size tell us? For a bounded self-adjoint family $x$ in a tracial probability space put, in $N$ noncommuting letters,
\[
 M_k^x(z)=\sum_{|w|=k}E(x_w)z_w,\qquad
 K_k^x(z)=\sum_{|w|=k}K_w(x)z_w.
\]
We say that a polynomial is an identity of $M_n(\mathbb C)$ when it vanishes on all $N$-tuples of complex $n\times n$ matrices.

\begin{prop}\label{pencilpi}
For $2$ bounded self-adjoint families $x,x'$ with tracial laws, the following conditions are equivalent at any given size $n$.
\begin{enumerate}
\item The scalar laws of $Y_A(x)$ and $Y_A(x')$ agree for every self-adjoint $A$.
\item Each $M_k^x-M_k^{x'}$ is an identity of $M_n(\mathbb C)$.
\item Each $K_k^x-K_k^{x'}$ is an identity of $M_n(\mathbb C)$.
\end{enumerate}
Under these conditions the $E_{M_n}$-moments of $B\otimes1+Y_A$ agree at every order, for all $A_1,\ldots,A_N,B\in M_n(\mathbb C)$.
\end{prop}
\begin{proof}
Put $D=M_k^x-M_k^{x'}$ for $k\geq1$. By (1) we have $Tr(D(A))=0$. This holds on all matrices, by taking a real basis of the Hermitian matrices and complexifying the coordinates. Write $D=\sum_i z_i Q_i$. The coefficients of $D$ are cyclic, so differentiation in the $i$-th matrix gives
\[
 0=\frac{d}{dt}\Big|_{t=0}Tr(D(A_1,\ldots,A_i+tB,\ldots,A_N))
   =k\,Tr(BQ_i(A)).
\]
Indeed each of the $k$ positions gives the same sum after rotating the word inside the trace. Thus each $Q_i$ is an identity, proving (2). The converse follows by taking traces, since the scalar laws have compact support.

Put $M=1+\sum_{k\geq1}M_k^x$. Decomposing a noncrossing partition according to the block containing the first point gives
\[
 M(z)=1+\sum_{j\geq1}K_j^x(z_1M(z),\ldots,z_NM(z)).
\]
Evaluate at $z_i=tA_i$ with $t$ formal. An identity of $M_n(\mathbb C)$ holds also on matrices over $\mathbb C[[t]]$, since its entries vanish as polynomials in the matrix entries. At order $k$ the right hand side uses $K_k^x(A)$ and terms from $j<k$ involving only lower order moments. Induction now gives the equivalence of (2) and (3).

For the last assertion put $C=(1-tB)^{-1}$. Expanding according to the number of occurrences of $Y_A$ gives
\[
 E_{M_n}\left((1-t(B\otimes1+Y_A(x)))^{-1}\right)
     =C M(tA_1C,\ldots,tA_NC).
\]
The right hand side is the same for $x'$ by (2).
\end{proof}

Write $k(n,N)$ for the first order at which the joint moments of $2$ bounded self-adjoint tracial $N$-tuples can differ when their scalar pencil laws agree at size $n$. We write $s_j$ for the standard polynomial, obtained by alternating the product of $j$ letters. For a homogeneous polynomial $P$ let $[P]$ be the average of its cyclic rotations.

\begin{thm}\label{pencil}
Equality of the scalar laws of all self-adjoint pencils of size $n$ implies equality of the joint moments through order $2n$. At order $2n+1$ the possible differences are alternating tensors. In particular
\[
 k(n,N)=2n+1\quad\Longleftrightarrow\quad N\geq2n+1.
\]
For $N=2n+1$ the example with symmetry $SO_N$ in Theorem~\ref{volume} attains this bound.
\end{thm}
\begin{proof}
In the proof of Proposition~\ref{pencilpi}, each $Q_i$ is an identity of degree $k-1$. By Amitsur and Levitzki \cite{al} there are no nonzero identities in degree less than $2n$, and the multilinear ones of degree $2n$ are multiples of $s_{2n}$. Polarizing each multihomogeneous component and then identifying the letters again, we see that in degree $2n$ only alternating tensors occur. Thus for $k=2n+1$ the coefficients of $D$ alternate in the last $2n$ positions. By cyclicity they alternate in all positions.

Conversely, an alternating polynomial in $2n+1$ letters is an identity by expansion along the first letter. The volume form in Theorem~\ref{volume} gives exactly such a difference of cumulants, and hence of moments at this order. Apply Proposition~\ref{pencilpi}. In larger dimensions we can add free standard semicircular variables, free from the given family.
\end{proof}

More generally $k(n,N)$ is the least degree of a homogeneous polynomial $P$ with $[P]\ne0$ and $Tr(P(A))=0$ on $M_n(\mathbb C)$. Indeed $D=[P]$ has the same trace as $P$, so the differentiation argument makes $D$ an identity. Identities are stable under the involution with self-adjoint letters, by evaluating at adjoint matrices. Hence either $D+D^*$ or $i(D-D^*)$ is a nonzero self-adjoint cyclic identity. We can use a small real multiple of this polynomial as the only higher cumulant by \cite{transport}. The first difference of moments is precisely this cumulant, and the pencil laws agree by Proposition~\ref{pencilpi}. The converse follows by taking $P$ to be the difference of the moment polynomials.

We can now compute the first undetermined order for small matrix sizes.

\begin{thm}\label{firstpencil}
For $n\geq3$ and $N\leq2n$ we have $k(n,N)\geq2n+2$, with equality precisely for $N=2n$. For the first $3$ sizes we have
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{|c|cccccc|}\hline
\rowcolor{heading}\boldsymbol{k(n,N)}&N=2&N=3&N=4&N=5&N=6&N\geq7\\ \hline
 n=1&4&3&3&3&3&3\\
 n=2&6&6&6&5&5&5\\
 n=3&10&10&10&9&8&7\\ \hline
\end{array}
\]
where all entries can be attained by changing a single cumulant of a free standard semicircular family.
\end{thm}
\begin{proof}
Suppose every identity of degree $k-1$ follows from $s_{2n}$. Writing $D=\sum_i z_iQ_i$ as above, each $Q_i$ is a linear combination of products $u s_{2n}(w_1,\ldots,w_{2n})v$ with words as arguments. A constant argument gives zero. Upon cyclic averaging we have
\[
 [z_i u s_{2n}(w_1,\ldots,w_{2n})v]
 =\frac{1}{2n+1}[s_{2n+1}(w_1,\ldots,w_{2n},v z_i u)].
\]
Indeed rotation of $2n+1$ blocks has positive sign. For a nonzero term we need $2n+1$ distinct nonempty words, at most $N$ of length $1$. Thus $k\geq4n+2-N$.

For $n\geq3$ the hypothesis holds at $k=2n+2$ by Leron \cite{leron}. At $k=2n+3$ it holds for $n=3$ by Drensky and Kasparian \cite{dk} and for $n=4,5$ by Benanti, Demmel, Drensky and Koev \cite{bddk}. These results apply after complete linearization, followed by identifying the repeated letters. This gives the lower bounds, since for $n=3$ we need at least $6$ letters at degree $8$ and at least $5$ at degree $9$.

To attain the bounds at $N=2n$ and $N=2n-1$, for $n\geq3$, use respectively
\[
 s_{2n+1}(z_1,\ldots,z_{2n},z_1^2),\qquad
 s_{2n+1}(z_1,\ldots,z_{2n-1},z_1^2,z_2^2).
\]
Both are identities with nonzero cyclic average. Indeed arrange the blocks on a circle with each square separated from the corresponding single letter. The squares can then be read off from the word, so the only contributions are block rotations, all with the same sign.

It remains to give examples in $2$ letters $a,b$. Put $C=[a,b]=ab-ba$. In sizes $1,2$ take $C^2,C^3$, respectively. Both have nonzero cyclic average, and the second has trace zero in size $2$ since $C$ is traceless. In size $3$ take
\[
 P=5bC[a,C^2]C-2C^5.
\]
The sum of its coefficients on the rotations of $a^3babab^3$ is $-5$, by expansion. On $3$ by $3$ matrices the Cayley-Hamilton identity gives $C^3=uC+vI$, where $u=Tr(C^2)/2$ and $v=\det C$, using the unnormalized trace. Thus
\[
 C[a,C^2]C=v[C,a],\qquad
 Tr(C^5)=uTr(C^3)+vTr(C^2)=\frac52vTr(C^2).
\]
Since $Tr(b[C,a])=Tr(C^2)$ we obtain $Tr(P)=0$, as desired.
\end{proof}

The program \texttt{thresholds.py} also checks these binary identities by evaluating on a diagonal matrix and a generic matrix. The same proof as above gives $k(n,2n-1)=2n+3$ for $n=4,5$. For any $n$ we can also construct an identity in $2$ letters by applying $s_{2n+1}$ to $2n+1$ distinct words of the same length whose beginnings can be recognized on a circle. For instance, take $l=\lceil\log_2(2n+1)\rceil$ and use the words
\[
 aab\,c_1 b\ldots c_l b,\qquad c_j\in\{a,b\}.
\]
The consecutive letters $aa$ mark precisely the beginnings of the blocks. As above, the cyclic average is nonzero and we get $k(n,2)\leq(2n+1)(2l+3)$.

A dimension count for trace identities in $2$ letters was given by Collins and Dykema \cite{cd}. We now want to preserve the symmetries and all the free frames as well.

\begin{thm}\label{hide}
Let $G\subset O_N^+$, $N\geq2$, and fix $n,m\geq1$. There are nonfree self-adjoint generators $x$ of $\mathcal A_N$, arbitrarily close in norm to $y$, with exact symmetry $G$, such that the moments agree with those of $y$ through degree $m$ and
\[
 Y_A(x)\quad\text{and}\quad Y_A(y)
\]
have the same scalar law for every self-adjoint pencil of size at most $n$. We can retain the free standard semicircular law on every $f(G)$-frame. If $G$ is defined by finitely many tensors we can take just one nonzero higher cumulant.
\end{thm}
\begin{proof}
Choose an even $k$ and consider the evaluation of the polynomials associated to the vectors of $Fix_{O_N^+}(k)$ on $N$ generic matrices of size $n$. By the independence of the noncrossing pairings, the dimension of the source and an upper bound for the dimension of the image are respectively
\[
 \frac{1}{k/2+1}\binom{k}{k/2},\qquad
 n^2\binom{k+Nn^2-1}{k}.
\]
The first grows exponentially and the second polynomially. Thus for large $k$ we have a nonzero fixed vector $w$ giving a polynomial identity. We can take $w$ real, and the reversed tensor gives an identity too, by transposition.

Start with a nonfree realization at $s=f(G)$ given by Theorem~\ref{realize}, using the single cumulant construction of Theorem~\ref{single} when applicable. For each nonzero higher cumulant take its adjoint vector $v$. Replace it by
\[
 w\otimes v\otimes\Theta w
\]
and apply the encoding of Lemma~\ref{encode}, choosing distinct output degrees above $m$. The tensor displayed above is fixed by $\Theta$, and its stabilizer is that of $v$, by contracting the outside factors. It is still killed by every $s$-frame. In every cyclic rotation in the encoding at least one of the $2$ outside factors remains uncut. Thus every term gives a polynomial identity, since concatenation is multiplication. This remains true on conjugating the coefficients.

Use the resulting vectors as adjoints of the higher cumulants, with sufficiently small positive multipliers as in Theorem~\ref{realize}. The encoding preserves the stabilizers and the frame condition. By Proposition~\ref{pencilpi} we have the required equality of pencil laws, since identities pass to smaller matrices by taking corners. In the case of a single higher cumulant we still have just one, by injectivity of the encoding.
\end{proof}

We now allow matrices between the factors, as in Bose, Dey and Ejsmont \cite{bde}. This changes the answer even for a single matrix size. We distinguish self-adjoint pencils from complex pencils, where the $A_i$ are arbitrary.

\begin{thm}\label{interleaved}
Consider $2$ self-adjoint tracial $N$-tuples $x,x'$. Equality of the moments
\[
 E_{M_n}(Y^{\varepsilon_1}B_1 Y^{\varepsilon_2}\ldots B_{k-1}Y^{\varepsilon_k}),
 \qquad Y=Y_A,\quad B_i\in M_n(\mathbb C),\quad\varepsilon_i\in\{1,*\},
\]
for all pencils of size $n$ is equivalent to equality of the joint laws of $Px,Px'$ for all real $s$-frames, with
\[
 s=\min(n^2,N)\quad\text{for self-adjoint pencils},\qquad
 s=\min(2n^2,N)\quad\text{for complex pencils}.
\]
Thus the least sizes forcing equality of the joint laws are $\lceil\sqrt N\rceil$ and $\lceil\sqrt{N/2}\rceil$, respectively, even when $x'=y$.
\end{thm}
\begin{proof}
We recover all ordered $*$-moments of the entries. Indeed between the entries in positions $(a_j,b_j)$ and $(a_{j+1},b_{j+1})$ insert the matrix unit $e_{b_j a_{j+1}}$ and take the $(a_1,b_k)$ entry at the end. Conversely the entry moments give all the indicated moments.

For self-adjoint pencils the diagonal entries and the real and imaginary parts above the diagonal give $n^2$ real linear forms in $x$. For complex pencils take the real and imaginary parts of all entries, giving $2n^2$ forms. In either case the forms can be prescribed arbitrarily. Their coefficient vectors span a space of dimension at most $s$, and every $s$-frame occurs among such lists. This proves the equivalence. If $s<N$, the examples of Theorem~\ref{volume} give sharpness.
\end{proof}

Let us return to $SO_3$. Take the Pauli matrices
\[
 A_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 A_2=\begin{pmatrix}0&-i\\ i&0\end{pmatrix},\qquad
 A_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Since $A_1A_2A_3=iI_2$ and the matrices anticommute in pairs, we obtain
\[
 E(Y_A(x)^3)=-6\lambda,\qquad E(Y_A(y)^3)=0 .
\]
Every real plane gives a free semicircular pair, but one matrix pencil recovers $\lambda$.

Before turning to isometries, consider the question of de la Salle \cite{dls} concerning the $*$-distribution of a single pencil with arbitrary complex coefficients. Here we know the moments of all words in $Y_A,Y_A^*$.

\begin{cor}\label{starpencil}
No finite matrix size, uniform in the number of variables, forces equality of the joint $*$-laws from equality of the scalar $*$-laws of all complex pencils. Thus the number denoted by $N$ in Section 3.3 of de la Salle \cite{dls} is infinite.
\end{cor}
\begin{proof}
At size $n$ take the system of Theorem~\ref{volume} in dimension $2n^2+1$. The real and imaginary parts of the $n^2$ entries of a pencil involve at most $2n^2$ real linear forms. Their coefficient vectors lie in a hyperplane, so the entries have the same joint $*$-law as for the free standard semicircular family. This gives the required $*$-law of the pencil, while the volume moment distinguishes the families.
\end{proof}

The dimension in this argument varies with $n$. In fact, for $2$ self-adjoint variables the scalar $*$-law of $x_1+ix_2$ already gives their joint law, by taking real and imaginary parts.

\section{Matrix tests for complete isometry}

For a linear map $u:V\to W$ between subspaces of noncommutative $L^p$-spaces put $u_l=id_{M_l}\otimes u$. De la Salle \cite{dls} asks whether testing
\[
 \|u_l(Z)\|_p=\|Z\|_p\qquad (Z\in M_l(V))
\]
at one size forces equality at every size, and likewise for $1+u_l(Z)$ and $1+Z$. Write $n_p$ and $n_p^{(1)}$ for the least sizes in the two tests. De la Salle proves that $m$ suffices for $p=2m$. In the remaining cases we can keep the dimension of $V$ fixed.

\begin{thm}\label{isometries}
For each $n\geq1$ there is a unital linear map between $2$-dimensional subspaces of a finite tracial von Neumann algebra which is isometric at size $n$ for all $0<p<\infty$ and fails at some larger size for each such $p$ outside the even integers. For the translated test a $1$-dimensional subspace suffices. Thus $n_p^{(1)}=n_p=\infty$ for these $p$.
\end{thm}
\begin{proof}
Use Theorem~\ref{hide} with $N=2$ at size $2n$. Inside the tracial von Neumann algebra of the semicircular pair put
\[
 c=y_1+iy_2,\qquad d=x_1+ix_2,\qquad
 u:span(1,c)\to span(1,d),\quad 1\to1,\quad c\to d.
\]
For $Z=B\otimes1+A\otimes c$ with $B,A\in M_n(\mathbb C)$ the matrix
\[
 \begin{pmatrix}0&Z\\ Z^*&0\end{pmatrix}
\]
is a translated self-adjoint pencil of size $2n$. By Proposition~\ref{pencilpi} its scalar law is unchanged on applying $u$ to the upper right entry and taking the adjoint below. Its absolute $p$-th moment is $E(|Z|^p)$, proving the isometry at size $n$.

If the equalities held at every size for some $p$ outside the even integers, even just for $B=I$, the theorem of de la Salle \cite{dls} on translated norms would give equality of the $*$-laws of $c,d$. Taking real and imaginary parts we would recover the same joint law for $y,x$, a contradiction. This proves both assertions. For the ordinary test dimension $2$ is minimal, since $\|A\otimes c\|_p=\|A\|_p\|c\|_p$ at every size.
\end{proof}

One can also determine the ordinary isometry threshold at the even integers.

\begin{thm}\label{evenp}
For $m\geq1$ we have
\[
 n_{2m}=\left[\frac m2\right]+1\leq n_{2m}^{(1)}.
\]
In particular the ordinary test already works at size $2$ for the exponent $6$.
\end{thm}
\begin{proof}
Suppose $m\leq2n-1$. Draw a path with $m$ edges and color its vertices alternately black and white. Each color uses at most $n$ vertices. Number the vertices of each color separately, and for each edge $e$ from white $j$ to black $i$ let $A_e=e_{ij}$. Evaluate the $2m$-th power of the norm at
\[
 Z=\sum_e A_e\otimes(z_e v_e+w_e v'_e)
\]
with arbitrary $v_e,v'_e\in V$ and independent complex parameters. Extract the coefficient of $\prod_e\bar z_e w_e$ from the trace of $(Z^*Z)^m$. The contributing terms are closed walks using every edge once in each direction. Indeed $A_e^*$ goes from black to white and $A_e$ goes from white to black. The alternation specifies which color to use even when the same index occurs on both sides. On a path there is only one such walk up to rotation. Indeed starting at an endpoint forces us to reach the other endpoint before turning back, since an early return would cut off the remaining edges. Thus the coefficient is $m/n$ times the trace of one alternating product of the $v_e^*,v'_e$ in the order of the walk. More generally, assigning matrix units in this way to any specified ordering shows that the multilinear traces
\[
 Tr(A_{\sigma(1)}B_{\tau(1)}\ldots A_{\sigma(m)}B_{\tau(m)}),
 \qquad \sigma,\tau\in S_m,
\]
in independent matrices are linearly independent up to cyclic rotation. We will use this observation below.

The alternating moments of the $v_e^*,v'_e$ exist by H\"older's inequality. We recover every alternating moment of length $2m$, and expanding the norm at any size proves complete isometry.

Conversely, let $2n\leq m$ and $r=2n$. Take variables $a_1,\ldots,a_r,b,c$ and, if $m>r$, further variables $d_j,e_j$ for $1\leq j\leq m-r$. Start with a free circular family, using $(y_i+iy_j)/\sqrt2$ on disjoint pairs of free standard semicircular variables. Change just the cumulant of order $2m$, keeping all the others fixed. On the words
\[
 a_{\sigma(1)}^*b\ldots a_{\sigma(r-1)}^*b\,a_{\sigma(r)}^*c\,
 d_1^*e_1\ldots d_{m-r}^*e_{m-r},\qquad \sigma\in S_r,
\]
assign the values $\lambda\,sgn(\sigma)$ with $\lambda$ real and nonzero. Extend by cyclicity and conjugate reversal, putting zero elsewhere. The distinguished letter $c$ makes these prescriptions consistent. Passing to real and imaginary parts is an invertible linear change from the variables and their adjoints. Hence \cite{transport} realizes this prescription for small $|\lambda|$.

Map the original variables to the corresponding new ones. The covariance is unchanged, so both lists are linearly independent. Write $A_i$ for the adjoint of the matrix coefficient of $a_i$, and $B,C,D_j,E_j$ for the coefficients of $b,c,d_j,e_j$. For invertible $B$ the difference of the $2m$-th powers of the norms is
\[
 2m\lambda\,Re\,tr\left(s_r(A_1B,\ldots,A_rB)B^{-1}C
 \prod_{j=1}^{m-r}D_j^* E_j\right),
\]
with normalized trace. Indeed through order $2m$ the only change in the moments comes from the prescribed cumulant, with $m$ rotations starting in a starred letter and their adjoints. At size $n$ this vanishes by Amitsur and Levitzki \cite{al}, and continuity removes the invertibility assumption. The same holds for the translated test since all shorter moments agree. At size $n+1$ take $B,D_j,E_j$ equal to the identity, choose $A_i$ with $s_r(A_1,\ldots,A_r)\ne0$ and take $C$ equal to its adjoint. This gives strict inequality for both tests.
\end{proof}

For the translated test the expansion also involves shorter words, in which the stars need no longer alternate. In order to use the path again, we will mark the positions of the missing letters.

\begin{thm}\label{translated}
For every $m\geq1$ we have
\[
 \left[\frac m2\right]+1\leq n_{2m}^{(1)}
 \leq\left\lceil\frac{3-\sqrt3}{2}\,m\right\rceil .
\]
In fact $n_{2m}^{(1)}=n_{2m}$ for $1\leq m\leq10$ and for $m=12$.
\end{thm}
\begin{proof}
The lower bound is Theorem~\ref{evenp}. Let $n\geq[m/2]+1$ and suppose the translated test holds at size $n$. In the trace of
\[
 \big((1+Z)^*(1+Z)\big)^m,\qquad Z=\sum_j t_j A_j\otimes v_j,
\]
take a coefficient of degree $k\geq1$ using $k$ distinct labels, each with a prescribed star or no star. Each matrix $A_j$ or $A_j^*$ can be chosen independently. Equality before and after applying the map gives a linear relation among the traces of words in these $k$ matrices. Its coefficients are differences of moments times the multiplicities with which the cyclic words occur.

For $k\leq2n$ all these coefficients vanish by the differentiation argument of Proposition~\ref{pencilpi}. At $k=2n+1$ the only possible relation is the alternating one, by the proof of Theorem~\ref{pencil}. But $k\geq m+2$. A cyclic order with all the starred letters together and all the unstarred ones together cannot occur. To separate like neighbors would require at least $k-2$ extra positions, whereas only $2m-k$ are available. Thus the alternating relation is excluded.

Suppose $k\geq2n+2$. We can replace $1$ in $1+Z$ by any unitary matrix tensored with $1$, by multiplying on the left. In the polarized relation we can therefore fill the unused unstarred and starred positions by $G$ and $G^{-1}$ respectively, for any invertible $G$. Indeed the relation holds for unitary $G$. For $G=U\exp(tH)$ with $U$ unitary and $H$ self-adjoint we continue from imaginary to real $t$ and use polar decomposition.

Cancel consecutive $G,G^{-1}$ in either order, also across the end of the word. The remaining factors alternate in type, and the remaining places occupied by $G,G^{-1}$, which we mark, are pairwise nonadjacent. The reduced list depends only on the cyclic order of the chosen letters. Between $2$ of the same type we have one mark, and between $2$ of opposite types we have none.

Suppose some moment difference is nonzero, and choose one for which this reduced length $2l$ is maximal. We can replace the marks of the $2$ types in the terms of this length by arbitrary matrices $B,C$ satisfying $BC=CB=0$, discarding the shorter terms. Indeed we can arrange that
\[
 t^{-1}G_t\to B,\qquad t^{-1}G_t^{-1}\to C\qquad (t\to\infty).
\]
View $B,C$ as maps in opposite directions between $2$ copies of $\mathbb C^n$. Since each image is in the other kernel, choose bases so $B$ identifies a first pair of coordinate blocks, $C$ identifies a second pair in reverse, and both are zero elsewhere. Use $G_t$ with factors $t,t^{-1},1$ on the first, second and remaining blocks. Divide the relation by $t^{2l-k}$ and pass to the limit.

As in Theorem~\ref{evenp}, place our $2l$ letters around the walk going out and back on a path of $l$ edges. We can start the numbering at any position on the circle. Alternation determines the vertex colors, and we need at most $d=[l/2]+1$ indices per color. Call an edge double if both its traversals are marked. We claim that we have a contradiction as soon as the number $q$ of double edges satisfies
\[
 d+q\leq n.
\]
To see this assign the corresponding matrix units to the unmarked positions. At the marked positions take $B,C$ to be the sums of the corresponding units of each type, with an independent scalar coefficient for each mark. A marked step of one type and a marked step of the other type cannot meet at a vertex unless they use the same edge. Indeed one arrives and the other departs, and on distinct edges this would make the marks consecutive.

Thus the only obstruction to $BC=CB=0$ comes from the double edges. Give each such edge a fresh index $j>d$, used in both colors. At either endpoint $i$ of this edge replace the corresponding coordinate vector in its marked matrix units by
\[
 e_i+e_j\quad\text{in }B,\qquad e_i-e_j\quad\text{in }C,
\]
using transposes for row vectors. This gives $BC=CB=0$ by orthogonality. The leading $d$ by $d$ corners are unchanged, and only these corners matter since each mark is between unmarked positions.

Take the coefficient using all the scalar parameters of the marks once. A nonzero trace must use every directed edge exactly once. The path forces our chosen cyclic order, and deleting the marks recovers the order of the $k$ labels. The coefficient is therefore a strictly positive multiple of the chosen moment difference, a contradiction.

It remains to place the letters. Number the positions modulo $2l$, and write the marks as $2i$ for $i\in I$ and $2j+1$ for $j\in J$, with $I,J\subset\mathbb Z/l\mathbb Z$. Folding the circle into the path pairs positions whose sum is a fixed odd residue $2a+1$. Every $a$ is possible. The number of double edges is
\[
 q_a=\#\{(i,j)\in I\times J\mid i+j=a\}.
\]
Thus some choice gives
\[
 q_a\leq\frac{|I||J|}{l}\leq\frac{(l-n-1)^2}{l}
 \leq\frac{(m-n-1)^2}{m},
\]
since $|I|+|J|=2l-k\leq2(l-n-1)$ and $n+1\leq l\leq m$. Take $n=\lceil\alpha m\rceil$ with $\alpha=(3-\sqrt3)/2$. The last bound is strictly less than $(1-\alpha)^2m=(\alpha-1/2)m\leq n-[l/2]$. This proves $d+q_a\leq n$. Hence all moment differences in the expansion vanish. We may repeat any of the $v_j$, so the translated test holds at every size.

For the small values take $n=[m/2]+1$. Here is the full finite check, included as \texttt{folds.py}. For each $n+1\leq l\leq m$ take all $I,J$ with
\[
 |I|+|J|\leq2(l-n-1),\qquad J\cap\big(I\cup(I-1)\big)=\emptyset .
\]
The second condition expresses nonadjacency. Empty sets give $q_a=0$, and otherwise by rotation we can take $0\in I$ and $|I|\leq|J|$. For each $I$ list the subsets of the indicated complement up to the size bound, and minimize $q_a$ over $a$. For $m\leq10$ and $m=12$ the minimum is always at most $n-d$. This finishes the proof.
\end{proof}

Does $n_{2m}^{(1)}=n_{2m}$ hold for all $m$? The first remaining case is $p=22$. At $m=l=11$ the sets $I=\{0,1,2,5\}$ and $J=\{3,6,7,8\}$ have no adjacent marks and $I+J=\mathbb Z/11\mathbb Z$. Thus every placement has a double edge. This limits the path argument and leaves open whether size $6$ suffices.

\hypersetup{linkcolor=black,citecolor=black,urlcolor=black}

\end{document}